\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={The Nondeterministic Rabin--Mostowski Index Problem on Infinite Trees Is Decidable},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Automata on infinite trees and games with counters}}
\newtheorem*{mainthm}{Main theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem*{claim}{Claim}
\newtheorem*{prop}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}
\newcommand{\N}{\mathbb{N}}
\newcommand{\J}{\mathcal{J}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\title{The Nondeterministic Rabin--Mostowski\\
Index Problem on Infinite Trees Is Decidable}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
Given a nondeterministic parity or Rabin automaton on full infinite trees, we decide whether an equivalent nondeterministic parity automaton exists whose priorities lie in a prescribed interval. The interval and the finite nonempty set of directions are part of the input. Whenever such an automaton exists, we construct one without assuming a bound on its size.

Colcombet and L\"oding reduced the problem to finding a single cost bound valid on every tree in the language. Successive tests of individual bounds give no stopping rule on negative instances. We show that a strategy refuting acceptance at a sufficiently large bound can be compressed on the same tree to refute a prescribed smaller bound, using a computable number of copies per position independent of both bounds. This yields a game on a finite arena in which one strategy and one bound must work for every infinite word produced, although the accepting run may depend on the word.

For explicit transition tables, decision and witness construction take at most fourfold exponential time for parity input and fivefold exponential time for Rabin input. Decision is EXPTIME-hard even for two directions and an explicitly listed nonempty alphabet. The optimal decision complexity remains open in general.
\end{abstract}

\section{Introduction}

Can a given parity automaton on infinite trees be replaced by a nondeterministic B\"uchi automaton? Consider the language $U$ of binary trees over $\{a,b\}$ with finitely many $b$'s on each branch. For each $k$, a B\"uchi automaton with $k+1$ states can count down to recognize the sublanguage $P_k$ of trees with at most $k$ occurrences per branch. Yet every B\"uchi automaton $B$ with $P_k\subseteq L(B)\subseteq U$ needs at least $k+1$ accepting states. No finite B\"uchi automaton can therefore recognize $U$. How can we tell when adding states will suffice?

A language is \emph{$J$-feasible} if a nondeterministic parity tree automaton with priorities in the integer interval $J$ recognizes it. Input automata are nondeterministic and tables may be partial. The largest priority recurring infinitely often on each branch must be even, so $[1,2]$ gives B\"uchi acceptance and $[0,1]$ gives co-B\"uchi acceptance.

\begin{mainthm}
There is a single algorithm that, given a finite parity or Rabin tree automaton for a regular language $L$ of full infinite trees and natural numbers $i\le j$, decides whether $L$ is $[i,j]$-feasible. The algorithm also applies when the finite nonempty set of directions is part of the input. On a positive instance one can effectively construct a witnessing automaton.
\end{mainthm}

This answers Colcombet's Conjecture~9.9~\cite{ColHab}.

In fact $\bigcup_k P_k\subsetneq U$. Off an all-$a$ spine, let the side tree at depth $k$ have $k$ levels of $b$'s followed by $a$'s forever. Section~\ref{sec:threshold} proves the state lower bound.

\subsection{Where the uniform bound enters}

Since Rabin's work on monadic second-order logic~\cite{Rabin}, several notions of index have arisen for tree automata. In Mostowski's standard form~\cite{Mostowski} a priority belongs to at most one state. The modern Rabin--Mostowski problem allows arbitrarily many states to share it~\cite[\S5.1]{Loding}. Niwi\'nski and Walukiewicz~\cite{NW} computed the nondeterministic index for deterministic inputs, and Facchini, Murlak and Skrzypczak~\cite[Theorem~1.2]{FMS} extended decidability to languages of game automata.

For general regular input, Colcombet and L\"oding~\cite[Theorems~1 and~2]{CL} found a way to compare an unknown target automaton with a fixed presentation $A$ of the language $L$. A \emph{guide} translates an accepting target run into an accepting run of $A$. Suppose an odd priority bounds the source priorities from above and an even one bounds the target priorities. Pumping the paired runs bounds the number of disjoint intervals in which both ceilings are attained. The resulting cost bound depends on the size of the target. Their reduction to uniform universality of distance-parity automata thus leaves a question of quantifiers. Is there \emph{one} bound that works on \emph{every} tree in $L$?

An even singleton reduces to a closure test~\cite[Theorem~5.1]{Loding}. For co-B\"uchi feasibility Colcombet, Kuperberg, L\"oding and Vanden Boom~\cite[Theorems~7 and~9]{CKLV} used a comparison $f\preceq g$ requiring $f$ to be bounded wherever $g$ is bounded. Their comparison allows an unrestricted nondeterministic B-parity automaton on the right. Bounding its cost by comparison with zero would require it on the left. Niwi\'nski and Skrzypczak~\cite[Theorem~12 and Corollary~24]{NS} obtain a decision procedure by requiring the \emph{output} to be guidable and show that this can change the answer. We require guidability only of $A$.

Idir and Lehtinen~\cite[Theorems~1--3]{IL} characterize feasibility by transduction games on a guidable input. One parameter $n$ must suffice for every input tree. For $[1,2j]$ they also characterize feasibility by attractor decompositions of accepting runs and by universal trees. The former condition ranges over all accepted trees. In the latter, regular accepted trees suffice. For B\"uchi feasibility the question becomes whether a single bound on the branching degree of the decomposition trees suffices for all accepted inputs. Colcombet et al.~\cite[p.~216]{CKLV} report an earlier announcement by Karpi\'nski on B\"uchi feasibility for which they knew of no written proof.

\subsection{From a tree of replies to one branch}

From $A$ and the target interval we build automata $A_n$ with the target priorities and $L(A_0)\subseteq L(A_1)\subseteq\cdots\subseteq L$. The monitor in $A_n$ compares source and target priorities. Each of its counters allows at most $n$ changes of body per invocation. The languages $L(A_n)$ need not be the counting languages $P_n$ of the example. A target automaton exists exactly when $D_n$, the inclusion $L\subseteq L(A_n)$, holds for some $n$. Testing $D_0,D_1,\ldots$ finds a witness whenever one exists. If every test fails, the search never stops, and even the tree witnessing failure may change with $n$.

On such a tree a player can refute acceptance by choosing a direction in reply to each proposed move of a run. We would like to write a finite table of replies at each node and inspect just one branch. Recording the counters would make the alphabet of tables depend on the very bound we seek. Why not keep just the reply of a history with the smallest count? In the example of Section~\ref{sec:even}, waiting keeps a history at count zero at every depth. Borrowing its reply after each voluntary increment lets a play repeat an even priority that the original strategy allows only once.

The width we bound in Theorem~\ref{thm:width} counts how many copies of one ordinary position must coexist in a table of replies. We turn a refutation at cap $F(n)$ into one on the same tree at cap $n$, with a computable width independent of both caps. The same graph must serve all fresh winning starts. A subcomputation may begin at any depth, and separate graphs for the different starts could accumulate at a common descendant. We distinguish the histories present when a region begins from those entering later. An ordinal controls the restarts of the first group, while induction on the number of positions at a node makes room for the later arrivals.

In the resulting finite game let $I_n$ mean that Inspector can force a word admitting an accepting run of cost at most $n$. We prove
\[
                 D_n\ \Longrightarrow\ I_n\ \Longrightarrow\ D_{F(n)} .
\]
Here $F(n)\ge n$ is effective, and the run can depend on the entire word. Colcombet's finite domination game result~\cite[Proposition~7.42]{ColHab} decides $\exists n\,I_n$ with precisely this order of choices. Section~\ref{sec:algorithm} completes the proof of the main theorem. Section~\ref{sec:word} gives a direct proof of the game result we need and extracts a sufficient cap from a finite strategy.

Colcombet and L\"oding~\cite[Lemmas~7 and~10]{CLfin} encoded positional refutations on finite trees after a change of bound. Here the tree may be infinite. The memory trade-offs in~\cite[Theorems~2, 5 and~6]{FHKS} concern the player seeking a bound. We compress the opposing player's replies.

\subsection{Consequences and scope}

The two inclusions in the index test can be prescribed separately. Given regular languages $P$ and $N$, we decide whether some $J$-feasible language contains $P$ and avoids $N$. Clemente and Skrzypczak~\cite[Theorem~1]{CS} give exponential-time algorithms for deterministic and game separators. We allow arbitrary nondeterministic separators in the interval. Specifying $N$ saves a complementation, and the reduction simplifies further when $N$ is fixed or its complement is given deterministically.

The index problem is EXPTIME-hard for every fixed interval containing an even priority, even with just two directions and an explicitly listed nonempty input alphabet. On binary trees the B\"uchi test applied to a language and its complement also decides weak monadic second-order definability.

Alternating output can impose several obligations at the same child and lies outside this argument. The undecidability result of Kuperberg, Niwi\'nski, Parys and Skrzypczak~\cite[Theorem~7.1 and \S8]{KNPS} concerns monadic second-order logic extended by index quantifiers. Here we ask the index question once of a fixed language, with no free parameters.

Our companion paper~\cite{PW} extends the response and branch game arguments to independent counters on binary trees. Its Theorem~1, combined with the Colcombet--L\"oding reduction, also implies the index and separation tests. We explain the reduction for arbitrary directions after proving separation. The proofs here are direct and give bounds for the particular monitors used in the index problem.

The accompanying \href{https://doi.org/10.5281/zenodo.25755157}{Lean 4 development} formalizes the main theorem, including witness construction, and the five numbered results. The sharper estimates, the complexity analysis and the results on separation and weak definability have separate proofs in this paper and lie outside the formalization.

\section{Guidance and simultaneous pumping}\label{sec:guided}

The automaton witnessing feasibility, if there is one, could be arbitrarily large. To obtain a test that we can construct before knowing it, we first choose a presentation of $L$ in which every potential witness can be followed one transition at a time.

\subsection{Conventions}

A full infinite tree is a map $\Delta^*\to\Sigma$, where $\Sigma$ is a finite alphabet and $\Delta$ a finite nonempty set of directions. Our nondeterministic automata have an initial state and a finite table of rows
\[
                       (q,a,(q_\delta)_{\delta\in\Delta}).
\]
Starting at the root in the initial state, a run chooses one matching row at each node for \emph{all} its children. Repeated rows make no difference. A tree is accepted if it has a run satisfying the path condition on every branch. For Rabin pairs $(G_k,R_k)$ each branch must visit some $G_k$ infinitely often and the corresponding $R_k$ only finitely often. Different branches may use different pairs, and an empty family rejects every branch.

We can store a transition priority in each successor and use any allowed priority at the root, since this only prepends one symbol to each priority sequence. Translating all priorities by an even integer preserves acceptance whenever the result is nonnegative. Reflection by $p\mapsto 2m-p$ for sufficiently large $m$ converts the minimum convention to ours, reversing the interval endpoints.

\begin{remark}[Boundary cases]
An empty interval cannot label the initial state. If $\Sigma$ is empty there are no trees, so a one-state table without rows suffices for every nonempty interval. We henceforth assume $\Sigma\ne\varnothing$. An odd singleton tests emptiness, and an even singleton with total tables tests universality. Whenever both parities are available, a rejecting sink can complete the table within the interval.

With partial tables an even singleton describes precisely the regular languages closed in the prefix topology~\cite[\S5.1]{Loding}. Indeed, arbitrarily deep finite runs yield a run by finite branching. Conversely, pruning states of empty language and all rows involving them, then making all remaining priorities even, recognizes the closure. Every original accepting run survives, and every finite run prefix in the pruned table extends to an accepting run on some tree by grafting witnesses at its frontier. If pruning removes the initial state, one state without rows suffices.
\end{remark}

\subsection{A fixed presentation and its guides}

The construction of Colcombet and L\"oding~\cite[Theorem~1]{CL}, also described in~\cite[Theorem~1 and Lemma~3]{NS}, produces a parity presentation $A$ of $L$ with the following property. For every parity automaton $B$ with $L(B)\subseteq L$, a \emph{guide} maps the current $A$-state and a whole $B$-row, including its source and letter, to a row of $A$. On every accepting $B$-run these local choices give an accepting $A$-run. The guide sees the target successors in \emph{all} directions before producing any of its own.

After converting a Rabin condition to parity by a deterministic word monitor on each path~\cite{Piterman}, we need a parity automaton $D$ for the complement of $L$~\cite{Rabin}. The following construction complements any nondeterministic parity tree automaton, so applying it twice supplies first $D$ and then $A$.

At a node labelled $a$, a \emph{selector} assigns a direction to every $D$-transition on $a$. On a path of triples (label, selector, direction), a nondeterministic word test looks for an accepting sequence of $D$-transitions starting in the initial state. Each transition must be assigned the recorded direction by the selector and must lead in that direction to the source of the next transition. After determinization and complementation of this test, $A$ guesses one selector per node and propagates the deterministic monitor to all children.

In the acceptance game of $D$ on a fixed tree, one player offers a transition and the other chooses a direction. A player unable to move loses. If $D$ rejects, positional determinacy for parity games on possibly infinite arenas~\cite{EJ,Zielonka} gives selectors refuting every attempted run. Conversely, following the guessed selectors through an accepting $D$-run would produce exactly the path forbidden by $A$. Hence $L(A)=L$, and we may complete $A$ with a rejecting sink.

Why can we make these guesses locally from a run of $B$? In a finite game one player offers a letter and rows of both $B$ and $D$ on it. The opponent chooses a direction, updating both states. A strategy forcing acceptance of both projections would unfold into a common accepted tree, since a history of directions determines a node. As $L(B)\cap L(D)=\varnothing$, the direction player wins.

Rejection of either projection is a Rabin condition. In some projection an odd priority must recur infinitely often with only finitely many higher priorities. A missing joint offer wins immediately for the direction player and can be represented by a winning sink. The Rabin player therefore has a positional winning strategy~\cite[Theorem~1.5 and Corollary~1.11]{Loding}.

For a fixed $B$-row the positional reply, as a function of the $D$-row, is the required selector, with arbitrary choices at unreachable positions. On an accepting $B$-run the strategy rules out every coherent accepting $D$-path. It follows that the selectors generate an accepting $A$-run. In particular, replaying the same $B$-rows from the same $A$-state reproduces the entire sequence of guided successor tuples. We only need this replay property on accepting $B$-runs.

\subsection{A count of disjoint intervals}

We pair an accepting $B$-run with its guided $A$-run. We use $p,h$ for the priority and ceiling in the source $A$ and $t,d$ for their counterparts in the target $B$. There are $s=|Q_A||Q_B|$ possible paired states.

Suppose the paired states coincide at the cuts of a nonempty half-open segment $[u,v)$ on a branch. We can repeat the context between them forever, copying every side subtree with its $B$-run. Equality at the cuts makes the copies fit, and every branch leaving the repeated path has an accepting suffix. If the largest $t$ on the segment is even, the new $B$-run thus accepts. Local replay forces the guide to repeat the original $A$-states on every copy. As this run too must accept, the largest $p$ on the segment must be even. This is the observation behind simultaneous pumping~\cite[Lemma~2]{CL}.

Lemma~\ref{lem:pump} assumes that $t$ is read on an accepting $B$-run and $p$ on its image under a fixed local guide. The current $A$-state and the entire current $B$-row determine the tuple of successor $A$-states. The same guide must produce an accepting $A$-run for \emph{every} accepting $B$-run.

\begin{lemma}\label{lem:pump}
Let $h$ be odd and $d$ even. On a path interval where $p\le h$ and $t\le d$, at most $s$ pairwise disjoint nonempty subintervals can each contain both an occurrence of $p=h$ and an occurrence of $t=d$.
\end{lemma}

\begin{proof}
The starting cuts of any $k\ge1$ disjoint pieces, together with the cut just after the last piece, give $k+1$ cuts in path order. We may shorten an unbounded last piece to a finite witness. Between any two cuts lies a complete piece, so on the intervening half-open segment the maxima are $h$ and $d$. The observation above forbids equal paired states at those cuts, even if the final cut itself exceeds a ceiling. Thus $k+1\le s$, giving the slightly stronger bound $s-1$.
\end{proof}

\section{Approximants with nested restarts}\label{sec:monitor}

The pumping argument counts conflicts, however far apart they occur. We want a monitor that reads the source priorities and emits one target priority per node. When a conflict interrupts a computation, it matters whether the current symbol has already been read. A \emph{restart} consumes it and installs a fresh body at the next node. A voluntary \emph{tick} discards the body just before consumption, leaving the same symbol for the new body. At the price of one tick we can thus resume from a fresh body even if the old one has stopped. This comparison will also let us compress refutations of the monitor.

\subsection{Syntax and names of moves}

The monitor is a term with finite control and a common cap $n\in\N$ on each counter separately, where $0\in\N$. Each syntactic occurrence has its own address, even when two subexpressions are identical.

\begin{enumerate}
\item A leaf is either empty or a one-symbol instruction. The latter consumes a permitted symbol, emits a prescribed priority and stops.
\item $T+U$ chooses a summand on its first move and stays in that summand.
\item $C(T)$ runs $T$. Just before reading a symbol it may tick once at this occurrence, incrementing its count and starting a fresh $T$ on the \emph{same} symbol. The tick must be followed by a consuming body move in that step. It is available even if the current body has stopped. At most $n$ ticks are allowed in one invocation.
\item $R_e(T)$ runs $T$ or takes an enabled consuming restart action, emitting $e$ and installing a fresh $T$ for the next node. The finite set of restart actions can depend on the input. Their priority $e$ dominates all body priorities, allowing equality. For even $e$ the body must have the form $C(U)$.
\end{enumerate}

Discarding a body clears its descendant counters, and fresh counters start at zero. An ancestor restart remains available independently of the descendant control. Processing nested ticks from the outside in ensures that a reset precedes any increment of a newly activated counter. With inactive counters kept at zero, ignoring the cap leaves finite control and a fixed finite list of increment, reset and idle operations per step. No silent iteration is possible.

In a product with an ordinary automaton or arena we name each move by
\[
        (\tau,\xi,\eta)
        =(\text{ordinary transition},\ \text{consuming address},\
                                       \text{tick flags}).
\]
The address $\xi$ specifies both the consuming instruction (including a particular restart action) and every intervening summand. The flags $\eta$ record the ticked ancestors in outer-to-inner order. Opening a sum and continuing in the same summand have the same name. We call $(\tau,\xi)$ the consuming action.

\begin{claim}[Fresh simulation]
Every legal continuation of a partially used term can be replayed from its fresh start at the same cap, preserving names and outputs and keeping each active count no larger.
\end{claim}

\begin{proof}
The consuming address tells an unopened sum which summand to follow. In a counted term the induction hypothesis on the body handles an unticked step, while a tick increments both related counts and starts identical fresh bodies. A consuming restart ignores the old body and makes the successor bodies identical. Even a spent singleton, which has no internal move left, can be discarded by an ancestor. These comparisons extend the same replay one step at a time and hence also apply to infinite continuations.
\end{proof}

If a fresh $C(T)$ ticks immediately, omitting this redundant tick leaves the same body control with one more unit available. The two offers have exactly the same replies in the games below. We shall use this observation when a tick inserted for the simulation coincides with a tick of the simulated play.

\subsection{The monitor for an interval}

An even translation puts the target bottom at $b=1$ or $2$ according to its parity. Let $d$ be the translated top and $[0,h]$ the source range. When $d$ is odd, an accepting target run visits $d$ only finitely often on a branch under this ceiling. When both ceilings are even, repeated hits of $h$ already certify source acceptance.

The conflict is already visible at $h=1$, $d=2$. Repeatedly emitting $2$ can certify acceptance even while the source keeps returning to $1$. On an interval missing one of the events $p=1$ and $t=2$ we can lower the corresponding ceiling. A simultaneous hit fits neither smaller range, so we reserve a one-symbol body for it. Lemma~\ref{lem:pump} suggests that we can bound how often we must switch between these bodies.

For fixed $b$ let $M(h,d)=\varnothing$ if $h<0$ or $d<b$. Otherwise, with distinct copies of every subterm, put
\[
 M(h,d)=
 \begin{cases}
 R_d\big(C(M(h,d-1))\big) & d\text{ odd},\\
 R_d\big(C(M(h-1,d))\big) & d,h\text{ even},\\
 C\big(M(h-1,d)+M(h,d-1)+S_h\big) & d\text{ even},\ h\text{ odd}.
 \end{cases}
\]
The first restart is enabled at every $p\le h$, the second only at $p=h$. The singleton $S_h$ reads any $p\le h$, emits $b$ and stops. No term reads above its source ceiling, and all outputs lie in $[b,d]$.

\begin{lemma}\label{lem:monitor}
At every finite cap, each accepting infinite computation of $M(h,d)$ reads a path with even largest recurrent priority. If $L$ has a presentation $B$ with priorities in $[b,d]$ and $h$ is the top priority of $A$, every tree in $L$ has an $A$-run carrying a simultaneous accepting monitor computation at cap $3s+2$, where $s=|Q_A||Q_B|$.
\end{lemma}

\begin{proof}
For soundness, an infinite computation without external interruption in a counted term eventually stays in its last body. Infinitely many top odd restarts reject, whereas infinitely many top even restarts witness infinitely many occurrences of the largest allowed source priority, which is even. With finitely many restarts the question passes to the final uninterrupted body. Structural induction applies since no leaf sustains an infinite computation.

For completeness we prove a stronger assertion. Whenever $L(B)\subseteq L$, the following policy works on every tree in $L(B)$ at cap $s-1$, hence also at $3s+2$. Given an accepting $B$-run and its guided $A$-run, the policy at a node sees only $(p,t)$ and its computation on the ancestral path. It therefore makes a single choice for all branches sharing that prefix.

At odd $d$ the policy restarts whenever $t=d$, and at two even ceilings whenever $p=h$. Neither wrapper uses optional ticks, since all remaining symbols meet the ceilings of the recursive call. In the third case $T_1=M(h-1,d)$ excludes the source event and $T_2=M(h,d-1)$ excludes the target event. The current body stays active as long as its ceilings permit.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Events at the current node & Body used for this symbol\\
\midrule
Neither & Keep $T_1$ or $T_2$ if active, otherwise use $T_1$\\
Only $p=h$ & $T_2$\\
Only $t=d$ & $T_1$\\
Both & A fresh $S_h$\\
\bottomrule
\end{tabular}
\end{center}
The first symbol follows the table for free. Each change of summand and each departure from a spent singleton costs a tick, even when another singleton follows. The policy never requests an impossible ceiling. For instance, $d=b$ forces $t=d$.

On a branch, mark the first symbol of one invocation of the third case and every symbol on which that occurrence ticks. We claim that the paired states at the marks are distinct. Equal states would give the same event type. Between two marks of type $p=h$ alone there must be a $t=d$ event, since otherwise $T_2$ would remain active. The symmetric argument applies to $t=d$ alone.

For two simultaneous-event marks the first already supplies both events. For two event-free marks the second must immediately follow a spent singleton, which also supplies both. In every case the half-open segment between equal marks would contradict the replay argument preceding Lemma~\ref{lem:pump}. There are consequently at most $s$ marks and $s-1$ ticks, even in interrupted invocations. A proposed overflow would itself supply a repeated mark.

On an infinite uninterrupted invocation, infinitely many odd restarts would contradict acceptance of $t$ under the current ceiling, while infinitely many even restarts accept. In all remaining cases a final uninterrupted subcall inherits an accepting target path. Induction proves acceptance on every branch at the same cap.
\end{proof}

\begin{example}[Tightness for the policy]
On unary trees over $\{x,y\}$ let $A$ remember whether the preceding letter was $y$, with priority $0$ initially and after $x$, and $1$ after $y$. A second automaton $B$ stays in priority $1$ until it guesses a switch on either letter to priority $2$, after which only $x$ is allowed. Both two-state automata recognize words with finitely many $y$'s, and the deterministic update of $A$ supplies the guide.

If $B$ switches on the second $y$ of $yyx^\omega$, the priority pairs before consumption and the choices for $[1,2]$ are
\[
\begin{array}{c|cccc}
(p,t)&(0,1)&(1,1)&(1,2)&(0,2)\\
\text{body}&T_1&T_2&S_1&T_1 .
\end{array}
\]
The policy spends $3=2\cdot 2-1$ ticks. The example gives no lower bound for other policies.
\end{example}

The approximant $A_n$ guesses the $A$-run and monitor computation together, checks the cap locally and stores each emitted priority in the child states. Only these emissions matter for acceptance, with an arbitrary allowed priority at the root. Inverting the translation gives a finite nondeterministic tree automaton in the original target interval.

\begin{corollary}\label{cor:approx}
The languages $L(A_n)$ increase with $n$, are all contained in $L$, and satisfy
\begin{equation}\label{eq:approx}
 L\text{ is }[i,j]\text{-feasible}
 \quad\Longleftrightarrow\quad
 \exists n\in\N\quad L\subseteq L(A_n).
\end{equation}
\end{corollary}

\begin{proof}
Increasing the cap preserves every legal run. Soundness in Lemma~\ref{lem:monitor} gives containment, so the displayed inclusion gives equality. In the other direction, the proof of completeness gives
\[
              L(B)\subseteq L(A_{s-1})\quad\text{whenever }L(B)\subseteq L
\]
for every target automaton $B$. Equality $L(B)=L$ supplies the required uniform cap. The one-sided assertion will also serve for separation.
\end{proof}

For the opening example, let $A$ be a guidable presentation of $U$ and take the target interval $[1,2]$. Applying the one-sided inclusion to the $(k+1)$-state automaton for $P_k$ gives
\[
                P_k\subseteq L\bigl(A_{|Q_A|(k+1)-1}\bigr).
\]
Now fix $n$ and let $m$ be the number of accepting states of $A_n$. Since $L(A_n)\subseteq U$, the lower bound in Section~\ref{sec:threshold} gives $P_m\nsubseteq L(A_n)$. Thus each $P_k$ is contained in some approximant, yet no single approximant covers even their union.

\section{Compressing the replies to a run}\label{sec:width}

To test the inclusion in~\eqref{eq:approx} we would like to describe a counterexample by putting a table of replies at each node of a tree. A table indexed by all counter values would give a different game for every cap. Instead we allow several copies of an ordinary position, with the incoming edge selecting the copy. How many different continuations must coexist at the same node?

\subsection{Games and response graphs}

On a fixed tree each node $v$ carries at most $W$ ordinary positions $q$, and $x=(v,q)$ denotes a position in this layered arena. Runner offers an enabled move $(\tau,\xi,\eta)$ of the arena and monitor. Defender sees the whole offer and chooses a reply leading to an ordinary position at a child or to a terminal outcome. Ordinary availability and the reply list, including destinations and terminal outcomes, depend only on $x$ and $(\tau,\xi)$. Only the monitor can further restrict offers by control, flags and cap. Thus changing tick flags while retaining legality cannot change the available replies.

A player without a move loses. Overflow loses for Runner before any reply, and an empty reply list on a legal offer loses for Defender. Runner wins an infinite play exactly when the largest recurring output is even. In a subgame an ancestor action may be treated as a terminal offer available in every control. When a destination test makes a reply terminal, we retain its name and intended destination so the enclosing game can resume there. Original terminal outcomes take precedence over all added tests.

A \emph{response graph of width $K$} gives at most $K$ copies of each $x$, a designated copy at each requested start, and a table at each copy. The table maps each named offer to a reply and, for a nonterminal reply, a child copy. A copy may encode finite control, but its table cannot query a counter. The graph must defeat every legal play at the specified cap from every designated entry. Unused slots and offers unreachable at that cap impose no constraint. Since the arena is layered over a tree, we can route all arrivals at a node before specifying the copies reached at its children.

\begin{theorem}[Bounded width of responses]\label{thm:width}
For every term $T$ above and $W\ge1$ one can compute $K_T(W)$ and a function $F_T(W,n)\ge n$ with the following property. For every $n$, every $N\ge F_T(W,n)$ and every such arena, one response graph of width $K_T(W)$ at cap $n$ suffices simultaneously for all positions where Defender wins from fresh $T$ at cap $N$. Starts may be requested at arbitrary nodes. The bounds are uniform in the arena and terminal outcomes.
\end{theorem}

The tables themselves may depend on the tree and both caps. Only the number of slots and the alphabet of offers have to be fixed in advance. In our application $W=|Q_A|$, Runner supplies a source row and a monitor move, and Defender chooses a direction.

\subsection{How histories follow a table}

The proof proceeds by induction on the term. Its components are response graphs already constructed for smaller games. A \emph{transfer} redirects an incoming edge to a certified fresh entry of another component at the same ordinary position, consuming no step and changing no real count.

For each actual history we keep a witnessing history in its current component, starting at the entry used at the last transfer. The two agree on ordinary positions, copies, named offers, replies and outputs since that entry, although the simulated control may be fresher. Two histories reaching a common copy can have different witnesses. Fresh simulation ensures that each legal offer extends \emph{that history's own witness}, with the reply fixed by the common table.

Once transfers cease, successive extensions give a single infinite simulated history from an entry. Unrelated witnesses at successive vertices would give no such parity guarantee. We refer to this requirement as the \emph{extending-witness invariant}. The main task in the induction is to rule out infinite plays that benefit from changing components indefinitely.

A leaf needs just one slot. At a fresh winning start the table gives a winning reply to every consuming offer, leaving the leaf spent. At a spent arrival only ubiquitous terminal offers matter. Their winning replies depend only on the position and offer, so the same slot serves a simultaneous fresh request.

For a sum, a fresh winning position wins in each summand. Both induction hypotheses apply once $N$ meets the larger cap requirement. Numbering the slots in each summand with its requested fresh entry first lets us superimpose the two tables. The consuming address identifies the summand even on the first move, and subsequent moves stay in it. Ubiquitous terminal offers again admit common replies, so the larger width suffices even when a summand is empty.

\subsection{Why two adjacent counts suffice}

For $C(T)$ and $N\ge F_T(W,n)$ let $U_k$ consist of the positions where Defender wins at cap $N$ with outer count $k$ and $T$ fresh. As $k$ increases, Runner has fewer choices, whence
\[
                     U_0\subseteq U_1\subseteq\cdots\subseteq U_N
                     \subseteq U_{N+1},
\]
where $U_{N+1}$ denotes the whole arena.

A winning partial body at count $k$ lies over $U_{k+1}$. Indeed, for $k<N$ we can simulate a fresh play at count $k+1$ against the partial body's winning strategy by inserting a tick before the first consumption. If the fresh play itself ticks immediately, the same tick serves both purposes and the partial simulation has one extra unit left. Terminal ancestor actions can be copied directly. Even a stopped body allows this comparison, and at $k=N$ the sentinel set suffices.

For each $0\le k\le n$ consider the game on $T$ alone in which any ordinary continuation outside $U_{k+1}$ loses immediately for Defender. From $U_k$ the original strategy restricted to plays without outer ticks wins this game at cap $N$, since every residual body is winning and passes the destination test just proved. Induction gives a graph $G_k$ at cap $n$ with entries at $U_k$.

Why do just two of these $n+1$ graphs suffice at a position $x$? The index $k$ of the incoming graph is a virtual count, a lower bound on the actual count $c_{\mathrm{real}}$. If it is high enough to defend a fresh body at $x$, we may start again at the least such index $m=m(x)$. If it is too low, the destination test says it misses by just one.

More precisely, on arrival from $G_k$ we have $x\in U_{k+1}$ and $k\le c_{\mathrm{real}}\le n$. Thus $m=\min\{j\in[0,n+1]:x\in U_j\}$ exists and $m\le k+1$. At a fresh requested start $k=m=0$. Transferring to the fresh entry of $G_m$ when $k>m$ and otherwise retaining the current copy leaves us at index
\[
       \ell=\min(k,m)\in\{m-1,m\}\cap[0,n],
       \qquad \ell\le c_{\mathrm{real}} .
\]

An unticked step continues in $G_\ell$, whereas a legal outer tick gives the inequalities
\[
               m\le \ell+1\le c_{\mathrm{real}}+1\le n.
\]
Since $x\in U_m\subseteq U_{\ell+1}$, the graph $G_{\ell+1}$ has a fresh entry at the \emph{current} node. We need only its first reply to the body part of the offer, with all inner flags unchanged. The table stores this reply and its routed child copy directly under the ticked name. Even when $\ell=m$ there is no need for a third slot at index $m+1$.

At the child the destination test and the real increment restore the arrival inequalities. In the boundary case $m=n+1$ only $n$ can be retained and no tick is legal. The two local indices are fixed by the table and require no inspection of the real count. After the last real outer tick every replacement strictly decreases the index. The extending-witness invariant then gives a suffix in a single body graph, where Runner loses.

\subsection{Restart at an odd priority}

For $R_e(T)$ with $e$ odd, let $U$ be Defender's fresh winning region for the whole loop at cap $N$. In the body game a restart ends the segment, and a nonterminal destination succeeds for Defender precisely when it lies in $U$. The original winning strategy passes these tests, so the compressed body graph can start afresh on every restart. Infinitely many restarts give the dominating odd priority, while finitely many leave a final body graph that defeats Runner. Both the width and the cap requirement of the body therefore suffice. The remaining case, treated in Section~\ref{sec:even}, reverses the effect of infinitely many restarts.

\section{Even restart and induction on width}\label{sec:even}

When the dominating restart priority is even, the preceding argument breaks down. A fresh winning entry at every restart says nothing about the parity of a play assembled from infinitely many such entries.

\begin{example}[Borrowing the reply at the smallest count]
Consider $R_2\bigl(C(R_1(\varnothing))\bigr)$ at any cap $n\ge1$. On a unary tree the positions at each depth are $X,Y,Z$, with each move leading to the next depth or to a terminal win for Defender. At $X$ Runner can wait or request passage, and at $Z$ can ask to return. These are inner restart actions of priority $1$, each with an optional tick. At $Y$ the only move is the outer restart of priority $2$, which clears the count and leads to $Z$.

A wait leads back to $X$. On a request at $X$ Defender can move to $Y$ or take the terminal win, and at $Z$ can return to $X$ or take the terminal win. Both replies are available with either tick flag. Consider the policy that grants passage to $Y$ exactly when the count \emph{after} the optional tick is zero, and returns from $Z$ exactly when Runner ticks there.

Starting at $(X,0)$, every play under this policy has at most one outer restart. A return from $Z$ brings the count to one, and waiting can only increase it or leave it unchanged. Thus Defender wins. Yet unticked waits supply a history at $(X,0)$ at every depth. Borrowing its reply to an unticked request at each return gives Runner the play
\[
      X\xrightarrow{\text{unticked request}}Y
       \xrightarrow{2}Z\xrightarrow{\text{tick},\,1}X
       \xrightarrow{\text{unticked request}}Y\longrightarrow\cdots .
\]
The real count never exceeds one, but priority $2$ now recurs infinitely often. The example rules out this way of merging histories of the given policy.
\end{example}

A successful transfer must preserve some record of the restarts still possible. We use an ordinal bound for histories already present when a region begins. The first restart of any of them must go strictly below this bound. A separate induction on width accommodates histories entering later, some of which will still be using their first body when the region ends.

\subsection{The cost of interrupting a body}\label{sec:rank}

Our term is $R_e(V)$ with $e$ even and $V=C(T)$. In this section only an action of the outer $R_e$ counts as a restart. In particular, a tick of $V$ is an ordinary move. The induction hypothesis for $V$ supplies the cap $b_0$ needed to defend one body at cap $n$. We allow two such bodies per unit of width, each with one extra tick for an interruption. Thus
\[
 b_0=F_V(W,n),\qquad L_0=0,\qquad
 L_w=L_{w-1}+2(b_0+1),\qquad N\ge L_W .
\]
Throughout the width induction all ranks refer to the original game with cap $N$ on every counter.

Why use ordinals if every winning defense allows only finitely many restarts per play? Runner may wait on a path of priority $1$ and leave at depth $k$ for a chain of exactly $k$ restarts of priority $2$, followed by priority $1$ forever. Waiting forever also loses. The initial position has restart height $\omega$.

For a winning Defender strategy $\sigma$ let $h\prec_\sigma h'$ mean that $h'$ extends a history $h$ in its strategy tree up to and including the next nonterminal restart. An infinite forward chain would have as its union a play consistent with $\sigma$ containing infinitely many restarts, hence a win for Runner. The converse relation is well-founded and defines the heights
\[
 d_\sigma(h)=\sup\{d_\sigma(h')+1:h\prec_\sigma h'\},
 \qquad \sup\varnothing=0 .
\]
An ordinary extension can only restrict the possible next restarts, whereas a restart strictly lowers the height.

The rank of a winning configuration is the least initial height of a winning strategy, a minimum since strategies form a set. The height of any residual winning strategy bounds the rank of its destination from above. Losing configurations have rank $\infty$, above all ordinals. We denote by $r(x,k)$ the rank at $x$ with count $k$ in $V$ and $T$ fresh. Restricting Runner's choices shows that $r(x,k)$ is nonincreasing in $k$.

If a partial $T$ at count $k<N$ admits a winning strategy of height $\gamma$, then
\begin{equation}\label{eq:shift}
                         r(x,k+1)\le\gamma .
\end{equation}
Indeed, inserting a tick as in Section~\ref{sec:width} maps fresh histories at $k+1$ into the partial strategy tree. The tick precedes the first body offer and coalesces with an immediate tick of the fresh play, in which case the simulation spends one fewer unit. An immediate restart or terminal ancestor offer is copied directly. The map follows every legal continuation and preserves extensions and each next-restart edge, including a restart on the first step. Induction on the image height proves~\eqref{eq:shift} without requiring injectivity or a strict decrease on a tick.

\begin{claim}[One body segment]
For an ordinal $\theta$ and an offset $a\in\N$ with $a+b_0+1\le N$, there is a response graph of width $K_V(W)$ at cap $n$ up to the next restart with the following properties.
\begin{itemize}
\item It admits every fresh entry with $r(x,a)\le\theta$.
\item Every ordinary arrival $y$, even at an interruption, satisfies $r(y,a+b_0+1)\le\theta$.
\item Every nonterminal restart goes to $y$ with $r(y,0)<\theta$.
\item Terminal outcomes favor Defender and every infinite play within the segment loses for Runner.
\end{itemize}
\end{claim}

\begin{proof}
To impose the rank conditions even on histories that compression may introduce, we make them terminal tests in a game on $V$ at cap $b_0$. Original terminal outcomes take precedence. An ordinary arrival failing its test loses for Defender, and a restart ends the segment with the stated destination test.

At a qualifying entry, a strategy of height at most $\theta$ from count $a$ in the original game passes both tests. Indeed, after $u$ outer ticks in the segment its count is $a+u$. All inner counters fit at $N$, and there is room for the extra unit in~\eqref{eq:shift} because
\[
                        a+u+1\le a+b_0+1\le N .
\]
Thus monotonicity and~\eqref{eq:shift} give
\[
 r(y,a+b_0+1)\le r(y,a+u+1)\le
 \gamma_{\mathrm{residual}}\le\gamma_{\mathrm{entry}}\le\theta .
\]
A nonterminal restart gives the strict drop $r(y,0)<\theta$, and an infinite play without a restart already loses for Runner.

The tests depend only on fixed parameters and ordinary destinations. The induction hypothesis for the proper subterm $V$ therefore applies to the modified game and reduces its cap from $b_0$ to $n$, preserving the tests. The offset $a$ selects a table. It is never added to a real counter, and the arrival test certifies rank at the specified offset whatever the actual control on arrival.
\end{proof}

\subsection{Simultaneous entries at arbitrary depths}\label{sec:domains}

A bound on the ranks present at the start of a region need not cover a fresh request arriving far below it. The width induction makes room for such requests. At a node with at most $w$ positions, either fewer than $w$ qualify under the old bound $\alpha$, or they all qualify and their largest rank gives a common smaller bound $\beta<\alpha$. The latter choice makes every restart of the initial group fall strictly below $\beta$.

For $0\le w\le W$ let $D=(D(v))_v$ consist of sets of ordinary positions with $|D(v)|\le w$. We write $x\in D$ when $x=(v,q)$ with $q\in D(v)$. Our induction assertion, simultaneous in $D$ and the ordinal $\alpha$, is the existence of a graph $E(w,D,\alpha)$ of width at most $k_w$ per position satisfying the following conditions.
\begin{enumerate}
\item All $x\in D$ with $r(x,0)<\alpha$ have simultaneous entries with fresh loop body.
\item Every ordinary arrival $y$ satisfies $r(y,L_w)<\alpha$, and every restart arrival satisfies $r(y,0)<\alpha$. These guarantees include the first arrival outside $D$, at which the graph returns control.
\item Original terminal outcomes favor Defender. Every infinite play remaining in the graph loses for Runner.
\end{enumerate}

The ranks are defined even outside $D$. Setting the domain empty outside a region confines a smaller invocation to that region, with a guarantee even on the first edge out. By the extending-witness invariant a partial history can enter a fresh component if it passes the entry test at that component's offset. Continuing with the prescribed successor of the same graph requires only the existing witness. The distinction will matter at region boundaries.

For $w=0$ there are no entries. For $w>0$ the smaller graph and the two body segments use the successive offsets
\[
 a_0=L_{w-1},\qquad a_1=a_0+b_0+1,\qquad L_w=a_1+b_0+1 .
\]
At an arrival $y$ we abbreviate $r(y,a)$ by $r_a$, so
\[
                       r_0\ge r_{a_0}\ge r_{a_1}\ge r_{L_w}.
\]
The segment claim of Section~\ref{sec:rank} carries a rank bound from $a_0$ to $a_1$, or from $a_1$ to $L_w$, on each ordinary arrival. Both applications are legitimate since $L_w\le L_W\le N$. We choose these graphs on the entire underlying arena so that a segment can continue beyond its initial region.

All histories at a node share one phase. We assign it from the root down, starting in \emph{waiting} and using the phase inherited from the parent and the ranks at $(v,q)$.
\begin{itemize}
\item While waiting, the qualifying positions are $G(v)=\{q\in D(v):r_{a_0}<\alpha\}$. If $|G(v)|<w$ a smaller graph suffices and the phase does not change. As soon as $|G(v)|=w$, an \emph{active} region begins with
\[
                  \beta=\max_{q\in D(v)}r((v,q),a_0)<\alpha .
\]
\item Within an active region of value $\beta$, the two relevant sets are
\[
 Y(v)=\{q\in D(v):r_{a_0}<\beta\},\qquad
 Z(v)=\{q\in D(v):r_{a_1}>\beta\}.
\]
If $|Y(v)|=w$, a new active region starts with the maximum at $a_0$, strictly decreasing $\beta$. If $|Z(v)|=w$, the old region ends and the waiting rule applies immediately at $v$, possibly activating again. Otherwise the same region continues.
\end{itemize}
The inequality $r_{a_0}\ge r_{a_1}$ makes $Y$ and $Z$ disjoint. At activation the maximum is attained and every $r_{a_1}\le\beta$, so neither boundary test fires again at that node. Consequently $|Y|,|Z|\le w-1$ at every active node with its newly assigned phase. A full $Z$ followed by immediate reactivation gives a \emph{larger} maximum.

\subsection{Routing within a continuing region}\label{sec:routing}

Four components serve different histories. The primary segment $P$ takes everything present at activation. The secondary segment $S$ receives later arrivals that qualify at the higher offset. Restarts of either segment enter a smaller graph $E_Y$ below $\beta$. A second smaller graph $E_*$ handles waiting and those late requests that still need the original bound $\alpha$.

We first define this last graph, since it must work across changes of phase. With phases assigned on the whole tree, let
\[
 D_*(v)=
 \begin{cases}
 G(v) & \text{if $v$ is waiting},\\
 Z(v) & \text{if $v$ is active}.
 \end{cases}
 \qquad E_*=E(w-1,D_*,\alpha).
\]
Here $Z$ uses the assigned $\beta$, so $D_*$ is empty at activation and has width at most $w-1$ everywhere. A single application of the induction hypothesis gives $E_*$ on this entire domain.

At a waiting node every fresh request lies in $G$ since $r_{a_0}\le r_0<\alpha$. It enters $E_*$. An ordinary arrival from $E_*$ has $r_{a_0}<\alpha$ and a restart has $r_0<\alpha$, so both stay in $G$ while the destination remains in $D$ and waiting. An unfinished $S$ from a preceding active region may also persist, as we show in Section~\ref{sec:boundary}.

In a region of value $\beta$ we take $P,S$ at offsets $a_0,a_1$, respectively, both with bound $\le\beta$, and $E_Y=E(w-1,Y,\beta)$ with $Y$ empty outside this region. At activation all arrivals and requests in $D$ enter $P$, since $r_{a_0}\le\beta$ there. A later fresh request with $r_0<\alpha$ enters $E_*$ in $Z$ and $S$ elsewhere, where $r_{a_1}\le\beta$. Late requests therefore never replenish $P$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\textit{Active components within a continuing region, for arrivals in $D$}\par
\smallskip
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Origin & Ordinary arrival & Nonterminal restart\\
\midrule
$P$   & $r_{a_1}\le\beta$, stay in $P$ & $r_0<\beta$, enter $E_Y$\\
$E_Y$ & $r_{a_0}<\beta$, stay in $E_Y$ & $r_0<\beta$, stay in $E_Y$\\
$E_*$ & $r_{a_0}<\alpha$, use the $Z$ test & $r_0<\alpha$, use the $Z$ test\\
$S$   & $r_{L_w}\le\beta$, stay in $S$ & $r_0<\beta$, enter $E_Y$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

For either kind of edge from $E_*$, the $Z$ test keeps the prescribed successor inside $Z$ and transfers to $S$ outside $Z$, where $r_{a_1}\le\beta$. Every arrival from $E_Y$ remains in $Y$, and a restart from either $P$ or $S$ enters $Y$ by the stronger inequality $r_{a_0}\le r_0<\beta$. In particular no such nonterminal restart is possible at $\beta=0$.

An ordinary move in $P$ or $S$ preserves the prescribed body copy, even if its arrival bound would no longer allow a fresh entry at the old offset. In particular, an ordinary arrival in $S$ can lie in $Z$ and still continue in $S$. The only transfers within the region are therefore
\[
                  P\longrightarrow E_Y,\qquad
                  E_*\longrightarrow S\longrightarrow E_Y .
\]
These arrows are acyclic. To obtain an infinite suffix in a single component we need to show that a play cannot keep changing regions.

\subsection{Boundaries and infinite plays}\label{sec:boundary}

Original terminal outcomes come first, then exits from $D$, and only then local routing. Every ordinary guarantee above implies $r_{L_w}<\alpha$, and every restart guarantee implies $r_0<\alpha$. The smaller graphs give these guarantees even on the first edge out, as required when returning control.

For an arrival still in $D$, the incoming edge carries the guarantee of its \emph{old} component. At a termination by $|Z|=w$ every position has $r_{a_1}>\beta_{\mathrm{old}}$. An ordinary edge from $P$ would have $r_{a_1}\le\beta_{\mathrm{old}}$, and one from $E_Y$ would have $r_{a_1}\le r_{a_0}<\beta_{\mathrm{old}}$. A restart from $P,E_Y$ or $S$ would have $r_{a_1}\le r_0<\beta_{\mathrm{old}}$. All are impossible, even if the waiting rule immediately installs a larger maximum.

At any activation the new maximum at $a_0$ covers all arrivals still in $D$. They enter the new $P$ together, including restarts, unfinished bodies and fresh requests. If $|Y|=w$ triggered the activation, this maximum is strictly smaller than the old one.

If a full $Z$ leads instead to waiting, the only survivors are arrivals from $E_*$ and ordinary arrivals from $S$. Here we must allow the old $S$ to continue. For instance, with $\alpha=7$ and $\beta_{\mathrm{old}}=6$ the inequalities for an ordinary $S$ arrival allow
\[
                         (r_0,r_{a_0},r_{a_1},r_{L_w})=(7,7,7,6).
\]
Although $r_{L_w}\le6$ and $r_{a_1}>6$, even the weaker requirement $r_{a_1}<7$ fails. Whether or not this particular tuple can occur, the inequalities alone cannot justify a fresh entry at $a_1$.

Both survivors keep the successor and witness supplied by their own graph. For $E_*$ an ordinary arrival has $r_{a_0}<\alpha$ and a restart has $r_{a_0}\le r_0<\alpha$. Its destination thus lies in $G$, still inside $D_*$. The old $S$ continues on ordinary moves with $r_{L_w}\le\beta_{\mathrm{old}}<\alpha$. A restart from this body gives $r_0<\beta_{\mathrm{old}}<\alpha$, permitting a fresh entry to $E_*$ if the destination is still in $D$ and waiting. There is at most one such $S$ at a waiting node, since its unique ancestral path fixes the most recent active region and every activation sends all arrivals to a new $P$.

\begin{claim}[Eventual residence]
Every infinite play staying in the domain eventually stays in one component.
\end{claim}
\begin{proof}
As soon as a play sees the beginning of an active region it enters $P$. The table confines it to $P$ and $E_Y$ throughout that region. Neither component can reach a full-$Z$ termination, even with immediate reactivation. Every subsequent change of region along this play must therefore strictly decrease $\beta$ and begin again in $P$. There is no infinite descent of ordinals.

A play entering midway through an active region could cross a full-$Z$ termination before seeing an activation. If it never sees an activation, it stays in the original region or eventually stays in waiting. In permanent waiting the only possible transfer is from the old $S$ to $E_*$. In a permanent active region the arrows of Section~\ref{sec:routing} are acyclic.
\end{proof}

By the extending-witness invariant the resulting suffix has a single simulated history in a body graph or a graph of smaller width. That component defeats it, and finite earlier transfers do not affect parity. This completes the induction on width.

\subsection{Effective copy and cap bounds}\label{sec:bounds}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:width}]
To count copies at $x=(v,q)$ we use the phase shared by all histories at $v$. Waiting needs only $E_*$ and possibly the old $S$. An active region can need both $P$ and $S$, since a body may continue without qualifying for a fresh entry. But $E_Y$ and $E_*$ have disjoint domains $Y$ and $Z$ there. We route the first edge out of a domain before allocating a slot at its destination, storing the final local copy number in that edge. Thus at most two bodies and one smaller graph contribute at $x$, giving
\[
 k_0=0,\qquad k_w=k_{w-1}+2K_V(W),
 \qquad k_w=2wK_V(W).
\]

For the cap, each segment uses $b_0$ units and one unit for~\eqref{eq:shift}. Continuing the old $S$ and sharing $E_*$ across the boundary into waiting avoids a third segment. Hence $L_W=2W(F_V(W,n)+1)$ suffices. In the induction assertion of Section~\ref{sec:domains} we take $w=W$, $D$ the whole arena and $\alpha$ the supremum of the set of ordinal values of $r$, plus one. Every fresh winning position now has an entry.

The resulting bounds, with $K_T=K_T(W)$ and $F_T=F_T(W,n)$, depend only on syntax, $W$ and, for the cap, $n$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Term $X$ & $K_X(W)$ & $F_X(W,n)$\\
\midrule
Leaf & $1$ & $n$\\
$T+U$ & $\max(K_T,K_U)$ & $\max(F_T,F_U)$\\
$C(T)$ & $2K_T$ & $F_T$\\
$R_e(T)$, $e$ odd & $K_T$ & $F_T$\\
$R_e(V)$, $e$ even & $2WK_V$ & $2W(F_V+1)$\\
\bottomrule
\end{tabular}
\end{center}
In particular $K_X$ is the maximum of $2^a(2W)^b$ over syntax paths, where $a$ counts occurrences of $C$ and $b$ counts even restarts on that path. The cap is obtained by iterating $u\mapsto 2W(u+1)$ on $n$ as many times as the maximum such $b$. The algorithm needs these numbers alone, although the proof of existence of the tables used ordinals.
\end{proof}

\section{The branch game and decidability}\label{sec:algorithm}

Theorem~\ref{thm:width} gives a finite alphabet in which to describe a refutation, before we know the cap. A strategy of one player will describe a whole tree of replies. The other player chooses a branch, and a word automaton looks for a defect along it.

For the completed guidable presentation $A$ with top priority $h$, let $W=|Q_A|$, $M=M(h,d)$ as in Section~\ref{sec:monitor}, and $K=K_M(W)$. At any fixed cap $n$ the acceptance game of $A_n$ on a tree is a parity game. Runner offers a source row and monitor move, and Defender chooses a direction. A winning Runner strategy unfolds into an accepting run because each direction history identifies one node and the strategy fixes its moves there. Conversely an accepting run supplies such a strategy. On a rejected tree Defender wins.

\subsection{A finite arena independent of the cap}

Builder uses a total nondeterministic parity presentation of $L$, for instance $A$ itself, for a candidate run. In each round Builder commits to the following data before Inspector chooses a direction.
\begin{itemize}
\item An input letter and a candidate transition from the current candidate state on that letter.
\item A complete table indexed by a source state of $A$, a copy in $\{1,\dots,K\}$ and a syntactic Runner move $(\tau,\xi,\eta)$. Each answer specifies a direction and a successor copy.
\end{itemize}

The candidate state follows the chosen direction, and we may number the initial copy $1$ by renaming. The table covers even syntactic offers that are illegal at the present node or counter value, with arbitrary answers in the prescribed range for unused entries. Since Builder commits before seeing the direction, a strategy unfolds by induction on direction histories into a single tree with one candidate run and one table at each node. Conversely any such labelling defines a Builder strategy.

On the word of rounds Inspector wants either of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{item:reject} The candidate run rejects along the chosen branch.
\item\label{item:path} From the initial source state and copy $1$ there is a path through the tables using legal source and monitor moves whose replies follow the chosen directions, with even largest recurrent monitor output and cost at most the proposed bound.
\end{enumerate}

A nondeterministic word automaton chooses privately between the two tests. For~\ref{item:reject} it complements the candidate parity condition and leaves all counters idle. For~\ref{item:path} it stores the source state, finite monitor control and copy. In each round it guesses a move, checks the source row and control, and reads the corresponding table entry. The reply must agree with the public direction and determines the new copy and source successor.

No counter guards a transition. The cost test alone enforces the cap, with resets and increments performed in order on forced substeps if needed. For example, a reset followed by a tick leaves value one and fails at bound zero.

\subsection{One strategy and a run for each outcome}

Suppose a run must guess on its first letter whether the next letter will be $a$ or $b$. Each word admits a correct guess, yet no online choice works against both continuations. Inspector likewise needs to select directions from the history of the game, whereas the path through the tables may depend on the entire outcome.

\begin{lemma}\label{lem:word}
Let a finite turn-based game produce an infinite word, and let a nondeterministic finite word automaton have a parity condition and finitely many increment/reset counters. They start at zero and do not guard transitions. The cost of a run is the supremum of all counter values, or zero if there are no counters. It is decidable whether
\begin{equation}\label{eq:word}
 \exists n\ \exists\sigma_P\ \forall \pi\text{ consistent with }\sigma_P\
 \exists\rho_\pi\quad
 \rho_\pi\text{ accepts the word of }\pi
 \ \land\ \cost(\rho_\pi)\le n .
\end{equation}
Here $\sigma_P$ is a strategy of player $P$ based on the history of the game. The run $\rho_\pi$ may use the whole outcome.
\end{lemma}

\begin{proof}[Proof by finite domination]
In Colcombet's Proposition~7.42~\cite[\S7.9, p.~141]{ColHab} we take the minimizing cost to be the least cost of an accepting run ($\infty$ on rejection) and the maximizing cost to be constantly $\infty$. The latter meets every finite threshold $m$. Thus in $\exists n\,\forall m\,\exists\sigma$ the strategy for $m=0$ suffices for all $m$.

The minimizing objective is a regular cost on words~\cite[Proposition~5.30]{ColHab}. The automaton reports every increment, guesses an even priority and a cut after the last larger priority, and requires infinitely many visits to the guessed priority by a B\"uchi test. Equivalence up to a change of bounds preserves uniform boundedness.
\end{proof}

This argument settles the decision question. Section~\ref{sec:word} gives an independent proof that also extracts a bound and avoids the history-determinization result marked unpublished in~\cite[Theorem~7.35]{ColHab}.

\subsection{The two implications}

Let $I_n$ assert that Inspector can force the disjunction of~\ref{item:reject} and~\ref{item:path} at bound $n$. Lemma~\ref{lem:word} decides $\exists n\,I_n$ with Inspector in the role of $P$. To relate this decision to the inclusions $D_n$, we claim
\[
        D_n\quad\Longrightarrow\quad I_n
              \quad\Longrightarrow\quad D_{F_M(W,n)} .
\]

\begin{proof}[Proof of the main theorem]
\emph{From inclusion to an Inspector strategy.}
Under $D_n$, the tree of any Builder strategy has either a rejecting candidate branch, witnessing~\ref{item:reject}, or an accepting candidate run. In the latter case the tree belongs to $L$ and hence to $L(A_n)$. An accepting $A_n$-run prescribes moves against which we can follow the announced replies, starting in copy $1$. The resulting outcome satisfies~\ref{item:path} at cost at most $n$.

The branch just found can depend on the entire Builder strategy. So far we know only that for each Builder strategy some outcome favors Inspector. At this \emph{fixed} $n$, storing the bounded counters makes the word objective $\omega$-regular. Determinacy therefore gives a single Inspector strategy winning against all Builder strategies, as required for $I_n$.

\emph{From a failed inclusion to a Builder strategy.}
If $D_N$ fails at $N=F_M(W,n)$, some tree in $L$ admits an accepting candidate run but no accepting $A_N$-run. On this very tree Defender wins the acceptance game at cap $N$. By Theorem~\ref{thm:width}, a single graph of width $K$ defeats every Runner play at cap $n$ from the initial entry.

Builder announces the candidate run together with these tables. Every branch fails~\ref{item:reject}, and a witness to~\ref{item:path} on any branch would be a legal accepting play against that graph at cap $n$. Hence this strategy defeats Inspector and $I_n$ fails.

The two implications and Corollary~\ref{cor:approx} identify feasibility with $\exists n\,I_n$. The algorithm needs only the numerical bounds of Theorem~\ref{thm:width}, so all its computations are finite. Once the decision is positive, testing regular inclusion $L\subseteq L(A_n)$ for successive $n$ terminates and returns a witnessing automaton.
\end{proof}

\subsection{Separation by a nondeterministic automaton}\label{sec:separation}

For separation we use $P$ for the positive language, $N$ for the negative language and $U$ for the allowed language, the complement of $N$. The index problem is the case $P=U$.

\begin{prop}[Separation]
Given regular $P,N$ on the same alphabet and directions and a nonempty interval $J$, one can decide whether there exists a nondeterministic $J$-automaton $B$ with
\[
                       P\subseteq L(B)\subseteq U,
          \qquad U=\Sigma^{\Delta^*}\setminus N ,
\]
and construct one whenever it exists. No disjointness promise is required.
\end{prop}

\begin{proof}
Only $U$ needs a guidable presentation. After conversion to parity the input for $N$ already serves as $D$ in Section~\ref{sec:guided}. Its complement gives approximants with $L(A_n)\subseteq U$. By the one-sided assertion following~\eqref{eq:approx}, every candidate $B$ with $L(B)\subseteq U$ satisfies $L(B)\subseteq L(A_n)$ for some $n$ depending on $B$. Thus we need exactly $P\subseteq L(A_n)$ for some $n$. This approximation principle appears for distance-parity automata in~\cite[Lemma~5]{CL}, with a size interpretation in~\cite[Remark~9.8]{ColHab}.

In the branch game only Builder's candidate changes, to a total presentation of $P$. The source states, monitor and reply tables still refer to $U$. Denoting the new inclusion and strategy assertions by $D_n^P$ and $I_n^P$, we have
\[
               D_n^P\ \Longrightarrow\ I_n^P\
                     \Longrightarrow\ D_{F_M(W,n)}^P .
\]

Indeed, under $D_n^P$ each Builder labelling either has a rejecting candidate branch or describes a tree in $P$ with an accepting $A_n$-run. Fixed-cap determinacy again gives $I_n^P$. Conversely a tree in $P\setminus L(A_{F_M(W,n)})$ supplies an accepting candidate and a simultaneous refutation at cap $n$. Lemma~\ref{lem:word} decides the existential question, and the same inclusion search produces a separator. The strategy, cap and separator may all depend on both inputs.
\end{proof}

For an odd singleton the criterion is $P=\varnothing$. For an even singleton it is $\overline{P}\cap N=\varnothing$, where the bar denotes topological closure. Indeed, pruning as in Section~\ref{sec:guided} recognizes $\overline{P}$, the least closed language containing $P$. Disjointness alone need not suffice.

\begin{remark}[The reduction to independent counters]
On binary trees each nested counter operation is a vector of independent operations, and each state priority can be emitted on both outgoing edges. The Colcombet--L\"oding approximants $C_n(U)\subseteq U$ are $J$-feasible and contain every $J$-feasible sublanguage of $U$ for some $n$ depending on that sublanguage~\cite[Lemmas~4 and~5]{CL}. A counter-free alternative accepting the complement of $P$ gives universality at cap $n$ exactly when $P\subseteq C_n(U)$. Theorem~1 of~\cite{PW} therefore yields the separation test and, for $P=U$, the index test~\cite[Theorem~2]{CL}.

For arbitrary finite direction sets we assign distinct binary codes of a common positive length. At a code boundary the alternating cost automaton chooses a whole offer and sends one obligation down each response code. Forced moves ignore intermediate labels and carry the chosen successor, padding priorities and operations with zeros and idles. Codes may share initial bits and can be lengthened to accommodate several operations. Every original tree occurs by sampling a binary tree at code boundaries. This preserves uniformity of the cost test without having to project a binary separator back to the original tree.
\end{remark}

\section{Extracting a bound from a finite strategy}\label{sec:word}

The inclusion search in Section~\ref{sec:algorithm} terminates on positive instances, but gives no estimate of the size of the first witness. We shall prove Lemma~\ref{lem:word} directly, replacing the search by a bound linear in the number of configurations of a winning strategy. The other factor will depend only on the word automaton.

A public history records the name of each move as well as the letter it produces, distinguishing even moves that produce the same letter. We encode forced outcomes by absorbing tails and pad nonempty menus to a common size by duplicating moves. An original strategy can ignore the duplicate names. In the reverse direction one can simulate the padded strategy by fixing a representative for each opponent move and remembering the strategy's own choices.

A bounded sequence of operations on a letter can be split into a fixed number of forced substeps, with deterministic idles for padding. The word automaton stores its chosen plan privately, emitting the original priority once and a least priority elsewhere. There is then one operation per counter per letter, and the cost measures intermediate values too.

\subsection{Two properties of a shortened product}\label{sec:profiles}

A finite summary of a block of letters must serve two purposes with opposite quantifiers. To recover a run from a winning strategy we need a cheap path for \emph{each retained entry} (realizability). To build a strategy from a bound we need to retain the profile of \emph{each sufficiently cheap path} (coverage). The strategy will choose summaries from public information alone.

A path on a finite word has a profile consisting of its endpoints, its maximum priority, and for each counter one of the three labels
\[
  0\ \text{(idle)},\qquad
  I\ \text{(increments without reset)},\qquad
  R\ \text{(at least one reset)}.
\]
The label $R$ permits increments on either side of a reset. The maximum of an empty priority sequence is $\bot$. A matrix assigns a set of profile labels to each ordered pair of states. Multiplication is relational composition, taking maxima of priorities and of counter labels in the order $0<I<R$. Thus concatenation of words corresponds to multiplication of their exact matrices. The diagonal empty profiles give the identity of this finite monoid.

Consider one state with a loop of priority $2$ that increments a single counter. Its matrix is already idempotent, since $I$ joined with itself is $I$. Yet traversing the loop $k$ times costs $k$. Replacing the increment by a reset makes arbitrary repetitions cost zero. What matters is whether any coordinate can accumulate increments without a reset.

A loop profile is \emph{good} if it has no $I$ coordinate. For an idempotent $f$ let $D_f$ be the submatrix of good loops, and define
\[
                                f^\#=fD_f f .
\]
Then $f^\#\subseteq f$, $ff^\#=f^\#f=f^\#$ and $(f^\#)^2=f^\#$. For the last identity, replacing one $D_f$ by $f$ and using idempotence gives one inclusion. In the other direction a witness $a\,d\,b$ with good loop $d$ has the same profile as the concatenation of $a\,d\,d$ and $d\,d\,b$, both in $f^\#$. We use $\mathcal M$ for the full matrix monoid or the submonoid obtained from the letters and identity by closing under multiplication and $f\mapsto f^\#$ on idempotents. All ideal comparisons will be within the chosen monoid.

A summary is \emph{realizable at cost $c$} on a block if every entry has a concrete path there with exactly that profile and cost at most $c$ starting at zero. It \emph{covers cost $n$} if it contains the profile of every concrete path costing at most $n$ on that block. The product of $k$ summaries realizable at $c$ is realizable at $kc$, since paths concatenate without counter tests and each reset-free stretch receives at most $c$ increments per block in each coordinate. Coverage at $n$ is preserved without changing $n$, since restarting any restricted path at zero cannot increase its cost.

\begin{claim}[Shortening an idempotent product]
Suppose $k$ consecutive blocks have the same idempotent summary $f$, and the automaton has $s\ge1$ states and $\ell$ counters.
\begin{enumerate}
\item If $k\ge3$ and each summary is realizable at $c$, then $f^\#$ is realizable at $2c$ on the union.
\item If $k\ge s(n+1)^\ell$ and each summary covers cost $n$, then $f^\#$ covers cost $n$ on the union.
\end{enumerate}
\end{claim}

\begin{proof}
For realizability, a witness $a\,d\,b$ prescribes $a$ on the first block, $b$ on the last and the \emph{same good loop profile} $d$ on every intervening block. The concrete paths realizing $d$ may differ. For each counter either all middle blocks are idle or each contains a reset. In the first case only the end blocks contribute. In the second a reset-free stretch receives increments from at most two adjacent blocks. Both cases give $2c$ and preserve the maximum priority exactly.

For coverage, among the $k+1$ boundaries of any path costing at most $n$, two have identical states and counter vectors. The intervening nonempty loop is good, since an increment without reset would change that coordinate. Coverage of the constituent blocks and idempotence put its profile $d$ in $D_f$ and the profile of each nonempty outside portion in $f$. For an empty outside portion, $d$ itself serves as the corresponding factor in $fD_f f$. Repeating $d$ at its base state leaves the joined label unchanged. This last operation is only a matrix calculation and reads no extra input.
\end{proof}

\subsection{Stable classes of matrices}\label{sec:classes}

The shortening operation of Section~\ref{sec:profiles} comes from the theory of regular cost functions~\cite{Col}. Our strategy needs to know when shortening can be postponed indefinitely. For some products arbitrarily many factors can be realized at bounded cost. For others we must eventually discard entries. The two-sided ideals of $\mathcal M$ distinguish the two cases.

The two-sided ideal classes of $\mathcal M$ are the equivalence classes of the preorder $x\le_{\J} y$ defined by $x\in\mathcal M y\mathcal M$. If $x=uyv$, then $x\mathcal M\subseteq u(y\mathcal M)$ and $\mathcal M x\subseteq(\mathcal M y)v$, whence
\[
 x\le_{\J}y\quad\Longrightarrow\quad
 |x\mathcal M|\le|y\mathcal M|,\qquad
 |\mathcal M x|\le|\mathcal M y|.
\]
Within one class, inclusion between principal right ideals or between principal left ideals is therefore equality. In particular, if idempotents $f,g$ in one class satisfy $fg=gf=g$, then $g\mathcal M\subseteq f\mathcal M$ gives $g\mathcal M=f\mathcal M$. As $f\in g\mathcal M$, we obtain $gf=f$ and hence $f=g$.

\begin{claim}[Stability]
An idempotent $f$ is \emph{stable} if $f^\#=f$. Stability is constant on the idempotents of a class, and $f^\#<_{\J} f$ for every unstable idempotent $f$.
\end{claim}
\begin{proof}
For idempotents $f,g$ in the same class with $g=xfy$, let
\[
                         a=fyg,\qquad b=gxf .
\]
Then $ba=g$, $ag=a$ and $gb=b$. The product $ab$ is idempotent, satisfies $f(ab)=(ab)f=ab$, and belongs to the class of $f$ since $b(ab)a=g$. Thus $ab=f$ by the preceding observation.

If $f=f^\#$, each entry of $g=bfa$ has a witness in $b\,f\,D_f\,f\,a$. Its good loop $d$ at a state $p$ factors through $f=ab$ into an edge $u$ of $a$ from $p$ to $q$ and an edge $v$ of $b$ from $q$ to $p$. Rotating the loop gives a good loop $vu$ of $g=ba$ at $q$. The outside paths $bfu$ and $vfa$ give entries of $g$, and inserting $vu$ between them preserves the entire label by commutativity and idempotence of maximum. Thus $g\subseteq g^\#$, proving equality. Symmetry gives the converse.

Finally $f^\#\le_{\J} f$ by definition. Equality of classes would imply equality of the two idempotents by absorption, which excludes unstable $f$.
\end{proof}

We call a class \emph{stable} if all its idempotents are stable, vacuously so if there are none. The next estimate explains why a finite game can afford to retain an arbitrarily long product in such a class.

\subsection{The cost of a product in one class}

We use a special case of the factorization forest argument~\cite{Simon,Kufleitner}. Suppose a nonempty list of matrices and its product lie in a single class $H$. Every nonempty contiguous factor has product in $H$, since it lies below each of its letters and above the whole product in the ideal order. Each internal cut receives the pair $(p,q)$ of prefix and suffix products of the \emph{whole} list. These labels remain fixed when we work inside a sublist.

\begin{claim}[Cut labels]
All nonempty intervals between occurrences of the same cut label have a common idempotent product. There are at most $|H|$ distinct labels.
\end{claim}
\begin{proof}
For an interval product $x$ between occurrences of $(p,q)$, we have $px=p$ and $xq=q$. Thus $\mathcal M p\subseteq\mathcal M x$ and $q\mathcal M\subseteq x\mathcal M$, both equalities within the class. For another such product $y$, we obtain $xy=x$ from $x\in\mathcal M p$ and $py=p$, while $xy=y$ follows from $y\in q\mathcal M$ and $xq=q$. Taking $y=x$ also gives idempotence.

Counting the prefix and suffix independently would give $|H|^2$ labels. Since the realization cost below grows quadratically in their number, it is useful to encode a whole pair by one member of $H$. For the fixed product $g=pq$ we have $g\mathcal M=p\mathcal M$ and $\mathcal M g=\mathcal M q$ by inclusion within the class.

For each right ideal $R=q\mathcal M$ occurring at a cut, choose a representative suffix $q_R$ and multipliers $x_R,y_R$ with $q_R=x_Rg$ and $g=y_Rq_R$. The image $z=x_Rp$ of the cut $(p,q)$ determines the ideal $R$ because
\[
                 z\mathcal M=x_Rg\mathcal M=R.
\]
It follows in particular that $z\in H$. Recovering $R$ gives us the multiplier $y_R$ and hence $p=y_Rz$, since $p\in g\mathcal M$ and $y_Rx_Rg=g$.

Finally, any other suffix $q'$ with $q'\mathcal M=q\mathcal M$ and $pq'=g$ has the form $qu$ with $gu=g$. Since $q\in\mathcal M g$, right multiplication by $u$ also fixes $q$. Thus $q'=q$, proving injectivity.
\end{proof}

Adding the costs of all pieces of a factorization can give an exponential estimate. A stretch crossing a boundary, however, can charge the second piece only up to its first reset. We therefore keep two estimates on the \emph{same} realizing path.

\begin{claim}[Quadratic cost within a stable class]
Suppose $H$ is stable and each block is realizable at $c$. For every entry of a nonempty factor with $r$ distinct internal cut labels there is a realizing path satisfying
\[
\begin{aligned}
   \text{total cost}&\le \gamma(r)c,\qquad
                  \gamma(r)=1+\frac{r(r+1)}2,\\
   \text{increments before the first reset in each coordinate}
                  &\le (r+1)c .
\end{aligned}
\]
The second bound applies to the whole path in a coordinate that never resets.
\end{claim}

\begin{proof}
For $r=0$ the factor consists of one block. Otherwise we split it at every occurrence of its first internal label $(p,q)$. The first piece is a single block and every other piece has at most $r-1$ internal labels. If the label occurs just once, concatenating the two paths gives the bounds since $\gamma(r)-\gamma(r-1)=r\ge1$.

For a repeated label the intervening pieces share an idempotent product $f$. Denote the first and last piece products by $a,b$. Although the labels refer to the whole list, $p$ ends in $a$ and $q$ begins with $b$, so $\mathcal M p=\mathcal M a$ and $q\mathcal M=b\mathcal M$. The identities $pf=p$ and $fq=q$ now give $af=a$ and $fb=b$. By stability,
\[
                   afb=afD_f fb=aD_f b .
\]
For the required entry we can therefore realize the same good loop profile on \emph{every} intervening piece. Induction supplies the paths there and on the last piece, while the first piece costs at most $c$.

In each coordinate the intervening pieces are either all idle or all contain a reset. Before the first reset we thus pay at most $c$ on the first piece and at most $rc$ on one further piece. An arbitrary reset-free stretch receives increments from at most two pieces. If it crosses a boundary, the first contributing piece costs at most $\gamma(r-1)c$ and the initial part of the second at most $rc$. Their sum is $\gamma(r)c$.
\end{proof}

Consequently $C_H=\gamma(|H|)$ suffices as a cost multiplier. For a class without idempotents we can take $C_H=1$, since the list has length one. Indeed, if $x,y,xy\in H$ then $xy\mathcal M=x\mathcal M$, so $xyu=x$ for some $u$. From $x(yu)^k=x$ every positive power of $yu$ lies between $x$ and $y$ in the ideal order. Some such power is idempotent by eventual periodicity.

\subsection{An online computation with finite control}\label{sec:stages}

We want a finite record of the input prefix from which one can recognize an accepting sequence of good loops. The factorization just used to bound costs need never be stored. Instead a succession of registers holds products of consecutive intervals. When an interval becomes too expensive to keep, its summary passes to a lower ideal class.

The $m$ ideal classes of Section~\ref{sec:classes} are ordered with strictly higher classes first, where $y<_{\J}x$ means $y\le_{\J}x$ and $x\not\le_{\J}y$. Stage $j$ corresponds to class $H_j$. The first stage receives the exact matrix of each letter. A register is empty or holds the product of a pending list of consecutive blocks. Appending a new block to this list gives a product $x$ and one of three updates.
\begin{enumerate}
\item If $x$ lies outside the stage's class, the stage emits $x$ and clears the register.
\item If $x$ stays in a stable class, the stage retains it.
\item If $x$ stays in an unstable class, $P$ may retain it or clear the register and emit any $y\in\mathcal M$ satisfying
\begin{equation}\label{eq:drop}
                 y\subseteq x \qquad\text{and}\qquad y<_{\J}x .
\end{equation}
\end{enumerate}
Entrywise inclusion preserves realizability on the entire pending interval, while strict descent ensures that the emitted block passes to a later class. Both tests use only the current product. The permission to delete entries may destroy coverage. In one direction we must therefore exhibit a strategy preserving coverage, whereas in the other we must recover a bound for \emph{any} winning finite-memory strategy.

Each emission represents the entire pending interval, including the new block, and reaches the next stage in the same round. Every arrival belongs to the current or a later class, by induction, since a product lies below each factor in the ideal order. A product staying in the current class therefore forces all its factors to be there. Both kinds of emission go strictly later. In particular, each stage receives at most one block per round and the last cannot emit.

\begin{claim}[Intervals at a cut]
At the end of a round the nonempty pending intervals, read from last stage to first, partition the input prefix in chronological order. If stage $j$ emits, then stages $1,\ldots,j$ are empty at round end. From any cut with these stages empty, infinitely many subsequent arrivals at $j$ cover the entire later input.
\end{claim}
\begin{proof}
An emission appends the entire interval to the next stage, preserving the partition. For stage $j$ to emit, every earlier stage must already have emitted in the same round. Starting with no earlier block pending, consecutive arrivals at $j$ partition an increasing prefix of the tail into nonempty blocks. Infinitely many such blocks exhaust the tail.
\end{proof}

\subsection{The finite winning condition}\label{sec:condition}

After each letter $P$ makes the summary choices for that round. The product of the pending registers in chronological order is the \emph{prefix summary}, with the identity for the empty prefix. We shall use two properties of an infinite play.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:fair} At each unstable stage, infinitely many arrivals imply infinitely many emissions.
\item\label{item:cut} There is a stable stage $j$ and a cut between rounds, possibly at the start, with stages $1,\dots,j$ empty. Stage $j$ never emits after the cut and receives infinitely many blocks. For some state $q$ the prefix summary at the cut, multiplied by a possibly empty finite initial segment of that stream, contains an entry from the initial state to $q$. The remaining stream splits into infinitely many nonempty finite groups, each with a product containing a good loop at this same $q$ with nonbottom even maximum priority.
\end{enumerate}

To see how a B\"uchi test can recognize~\ref{item:cut}, suppose each round reports its arrivals, emissions and final registers. The test guesses a stable stage $j$ and a cut with the first $j$ registers empty. At the initial cut the prefix product is the identity. A cut at the end of a round uses the updated registers. Only subsequent arrivals at $j$ enter the stream, and any subsequent emission there rejects.

The test guesses $q$ and checks reachability of $q$ after a possibly empty initial segment. Its accepting bit is still zero. From then on the test guesses group boundaries only on arrivals, after multiplying in the incoming block. It checks the required loop at the same $q$ and starts the next product at the identity. The bit is set precisely on a report completing a nonempty group and cleared on every other report, including rounds with no arrival at $j$. Thus one completed group followed by silence cannot satisfy the B\"uchi condition.

Only~\ref{item:cut} is required for a win. It implies~\ref{item:fair}, since every earlier stage must emit infinitely often to supply $j$, every later one receives only finitely many blocks once $j$ stops emitting, and $j$ itself is stable.

The parity game can recognize the grouping directly, without guessing the cut. The deepest stage $j$ reached in a round retains its incoming block $a$. If its register just before the arrival holds $x$, we call $f$ a \emph{return} when
\[
           xf=x,\qquad f\in a\mathcal M,\qquad x,a,f\in H_j .
\]

The register $x$ and the first block $a$ already determine the product of a whole return interval if one exists. Indeed, $xf=x$ gives $\mathcal M x=\mathcal M f$ by equality of classes. Since $f\in\mathcal M x$, every other return $g$ satisfies $fg=f$, and the same calculation with $g=f$ shows that $f$ is idempotent. On the other hand $f\mathcal M=a\mathcal M$, so $g\in f\mathcal M$ and $fg=g$. Thus $f=g$, as claimed.

Let $u$ be the product of registers strictly later than $j$, in chronological order. The round is a \emph{hit} if $H_j$ is stable, $x$ exists, and there is a return $f$ such that $ux$ reaches some $q$ from the initial state and $f$ contains a good loop at $q$ with nonbottom even maximum. All these tests are finite table lookups after precomputation.

\begin{claim}[Recognizing the cut]
Assigning priority $2j$ on a hit and $2j-1$ otherwise, where $j$ is the deepest stage reached in the round, recognizes~\ref{item:cut}.
\end{claim}

\begin{proof}
Let $j$ now be the last stage receiving infinitely many arrivals. After its last emission (or from the start) the later registers are frozen. Just before a block arrives at $j$, earlier stages may still hold part of that block. Hence $ux$ describes the prefix \emph{before the entire block}. If another such boundary has the same $x$, the intervening nonempty product $f$, beginning with $a$, satisfies $xf=x$. Since the list stays in $H_j$, all its factors, including $f$ and $a$, belong to $H_j$. The return detected at the first boundary is therefore exactly $f$.

The stage in~\ref{item:cut} must be this $j$. At infinitely many boundaries just before a new group the register has the same nonempty value $x$, even when the initial segment was empty. The prescribed prefix followed by complete loops still reaches $q$. Between any two selected boundaries, concatenating the prescribed loops gives a good loop with even maximum at $q$. Each selected boundary thus gives a hit.

Conversely, from infinitely many hits at $j$ we can select a subsequence with the same $x$ and witnessing $q$. The cut just after the last emission, or the initial cut if there was none, has the required empty registers. The stream up to the first selected boundary provides the initial segment with prefix entry in $ux$. By uniqueness each intervening product supplies the required loop, and these intervals partition the remaining stream.

Eventually no round reaches a later stage. Both priorities at $j$ dominate every priority of earlier stages, so the largest recurrent priority is even exactly when hits at $j$ recur infinitely often.
\end{proof}

\subsection{Coverage from a public strategy}

Suppose~\eqref{eq:word} holds with bound $n$. On original turns $P$ follows the given strategy. The new decisions must depend only on the public history, which records the letters and past summary choices and thus determines every pending list. The history may be arbitrarily long here. Finite memory will follow from solving the finite parity game.

At an unstable stage of class $H$, the strategy retains the product while it stays in $H$ and the list has at most $k|H|$ internal cuts, where $k=s(n+1)^\ell$. If the product stays in $H$ for one more cut, some label occurs at least $k+1$ times. Consecutive occurrences delimit $k$ nonempty factors of a common idempotent product $f\in H$. For the outside products $u,v$ the strategy replaces $x$ by $y$ as follows.
\[
                  x=u f^k v,\qquad y=u f^\# v .
\]
Since $y\subseteq x$ and $y\le_{\J}f^\#<_{\J}f$ with $f$ in the class of $x$, the emission is allowed by~\eqref{eq:drop}. Coverage at cost $n$ follows inductively from exact letter matrices, multiplication and the coverage part of the shortening claim, even for $k=1$ or $2$. The bound on retained lengths at unstable stages ensures~\ref{item:fair}.

On any outcome there is a last stage $j$ receiving infinitely many blocks, since the first receives every letter. It emits only finitely often and is therefore stable by~\ref{item:fair}. Just after its last emission, or at the start if it never emitted, the interval claim gives the required empty registers and shows that subsequent arrivals account for the entire tail.

Only now do we use the accepting run of cost at most $n$ promised for this particular outcome. Some state $q$ and counter vector recur infinitely often at the block boundaries. The initial segment can end at such a recurrence after the last priority exceeding the largest recurrent one. Further recurrences can be spaced so that every intervening group sees that recurrent maximum. It is even, and equality of the endpoint vectors gives good loops. Coverage places the prefix entry and all these loops in the corresponding products, verifying~\ref{item:cut}.

\subsection{One factor for the size of the strategy graph}\label{sec:recurrence}

A winning strategy in the finite parity product can be taken positional, giving finite memory in the game of summaries. For any finite-memory winning strategy, contracting each round to a labelled edge gives a graph with $q_{\mathrm{str}}$ reachable configurations at round boundaries, including all strategy memory.

Bounding the number of arrivals separately at each unstable stage could introduce a factor $q_{\mathrm{str}}$ at every such stage. At an unstable stage, the rounds \emph{inside} distinct incoming blocks of a single list give disjoint sets of configurations, so we can pay this factor only once. We adapt the interval argument of the \href{https://github.com/zxcipo753/uniform-decidability-multicounter-distance-parity-tree-automata}{companion source}~\cite{PW} to the deletions in~\eqref{eq:drop}.

For an interval $X$ of whole rounds let $S(X)$ consist of the configurations immediately before its rounds. The set $S^+(X)$ also includes the final boundary, so an empty interval at a cut has one such configuration.

\begin{claim}[Disjointness at an unstable stage]
For successive incoming blocks of one list at an unstable stage, up to and including its clearing arrival if present, the sets $S$ are pairwise disjoint. For a still pending list they also avoid every boundary after its last arrival through the current cut.
\end{claim}
\begin{proof}
A repetition between two blocks would give a cycle containing the last round of the earlier block, hence an arrival, but no emission at that stage. The possible clearing at the end of the later block lies outside the cycle. The same reasoning applies to a repetition at a subsequent boundary while the list is pending. Repeating either cycle in the strategy graph would violate~\ref{item:fair}.
\end{proof}

Only stable classes will contribute multipliers. With $C_H$ as above, define
\begin{equation}\label{eq:cost}
 c_0=1,\qquad c_j=(1+a_j)c_{j-1},\qquad
 a_j=\begin{cases}
 C_{H_j} & \text{if $H_j$ is stable},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}

\begin{claim}[Realization costs]
For each stage $j$ the following bounds hold.
\begin{enumerate}
\item Every emission and every nonempty factor of a retained list at $j$ is realizable on its interval $X$ at cost $c_j|S(X)|$.
\item The pending product of stages $j,\ldots,1$ at any cut is realizable on their joint interval $X$ at cost $c_j|S^+(X)|-1$.
\end{enumerate}
\end{claim}
\begin{proof}
We argue by induction on $j$, starting with single letters of cost at most one and the empty pending product of cost zero. For the first bound each incoming block has the preceding stage's bound. At an unstable stage these costs add over disjoint sets, and deletion only removes entries. At a stable stage the incoming costs are each at most $c_{j-1}|S(X)|$. The quadratic estimate bounds the retained part by $C_{H_j}$ times this quantity, and a clearing contributes at most one additional block.

For the second bound decompose $X=YZ$, where $Y$ is pending at $j$ and $Z$ at the earlier stages. An empty $Y$ leaves just the induction hypothesis. At an unstable stage $S(Y)$ and $S^+(Z)$ are disjoint, so the first bound for $Y$ and the preceding pending bound for $Z$ add to at most $c_j|S^+(X)|-1$. At a stable stage the retained part costs at most $(c_j-c_{j-1})|S(Y)|$, giving the same conclusion since both sets are contained in $S^+(X)$.
\end{proof}

\begin{proof}[Conclusion of the direct proof of Lemma~\ref{lem:word}]
The cut in~\ref{item:cut} identifies a prefix, which we extend through the indicated initial segment. If the segment is nonempty, the earlier stages are empty just after its last arrival, so the extended prefix is again the full pending product. Its cost is at most $c_m q_{\mathrm{str}}-1$. Each later group is a retained factor at the stable stage $j$ and costs at most
\[
               (c_j-c_{j-1})q_{\mathrm{str}}\le c_m q_{\mathrm{str}}-1 .
\]
The interval claim makes these groups consecutive and exhaustive.

The prefix path and the loops concatenate at the same state $q$. In each coordinate a reset-free stretch receives increments only from its two end blocks, since a complete intervening good loop without a reset is idle there. Hence
\[
                        \cost(\rho_\pi)\le 2(c_m q_{\mathrm{str}}-1).
\]
Each group realizes its exact even maximum. Since priorities range over a finite set, the largest group maximum recurring infinitely often is the largest priority recurring infinitely often on the path. The run therefore accepts.

Player $P$ can simulate the auxiliary choices internally from the original history. Every opponent play against this projection lifts to a play against the fixed winning strategy. The strategy and bound above are common to all outcomes, while the realizing paths may depend on the outcome, as in~\eqref{eq:word}.
\end{proof}

For the branch game we thus obtain a second witness construction. A winning strategy graph and the ideal classes determine
\[
       n_*=2(c_m q_{\mathrm{str}}-1),\qquad N'=F_M(W,n_*).
\]
Since $I_{n_*}$ implies $D_{N'}$, we can write $A_{N'}$ directly. The same cap computation gives a separator with the candidate automaton for $P$.

\section{Complexity and weak definability}\label{sec:time}

The direct cap bound lets us count the cost of writing a witness as well as deciding whether one exists. We count bit operations on explicit lists of the alphabet, directions, states, rows and Rabin pairs, with numbers and interval endpoints in binary.

We denote polynomial upper bounds in the input length by $\mathcal E_0$, and upper bounds of the form $2^f$ with $f\in\mathcal E_a$ by $\mathcal E_{a+1}$. Each level is closed under polynomially many sums and fixed products. For $a\ge1$ raising a number at level $a$ to a power at level $a-1$ stays at level $a$, as one sees by taking logarithms.

\begin{prop}[Explicit tables]
The following time bounds include preprocessing and construction on positive instances.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Input tables & Index & Separation\\
\midrule
Parity & $\mathcal E_4$ & $\mathcal E_3$\\
Rabin & $\mathcal E_5$ & $\mathcal E_4$\\
\bottomrule
\end{tabular}
\end{center}
For separation the negative input determines the row, even when the positive input is Rabin. For an index input promised to be a guidable parity presentation, the bound is $\mathcal E_3$, or $\mathcal E_2$ if the number of distinct source priorities is bounded by a fixed constant.
\end{prop}

To see where the exponentials enter, suppose the presentation tables have size at level $a$ and the highest source priority is at level $a-1$ (constant for $a=0$). The monitor and copy bounds stay at level $a$. Listing all possible response tables takes us to $a+1$, as does forming the matrix monoid. The joint registers of the word game account for the last increase, to $a+2$.

\subsection{Preparing the presentations}

Before constructing an index game we can sometimes answer immediately. The sorted priorities of the parity presentation, after any Rabin conversion, split into maximal consecutive groups of the same parity. If there are $k$ groups and $J$ contains $k$ consecutive priorities starting with the parity of the first group, these priorities label the groups in order. This nondecreasing map preserves the parity of each recurrent maximum. Failure of this test says nothing about other presentations.

After compressing the used priorities in order and preserving parity, we have polynomial-size nondeterministic B\"uchi path tests. For Rabin acceptance the test guesses a pair and a cut after the last red visit, then requires infinitely many green visits. For parity it guesses an even priority and a cut after the last larger priority, then requires infinitely many visits to the guessed priority. Determinizing an $r$-state test uses $2^{O(r\log(r+1))}$ states and $O(r)$ priorities~\cite[Theorem~3.10]{Piterman}. Given the transition relation on a letter, the ordered-tree updates and priorities can be enumerated within $2^{\mathrm{poly}(r)}$ time. Reflection or complementation costs at most a constant factor in the number of priorities.

At a complementation step of Section~\ref{sec:guided}, $u$ rows give at most $|\Delta|^u$ selectors per letter. Scanning the rows gives the coherent-path relation for one selector and direction. Thus a parity table at level $b'$ yields an explicit table at level $b'+1$ with highest priority at level $b'$. Propagating a deterministic path monitor for the initial Rabin conversion has the same cost.

The index test needs two complementations and separation needs one on the negative input. These double and single exponentials for obtaining a guidable presentation are classical~\cite[\S4.3]{Loding}. For the state and priority counts see also~\cite[discussion after Corollary~14]{NS}. The size lower bound in~\cite[Proposition~4.8]{Loding} concerns the intermediate guidable presentation. We can use $A$ itself as the candidate in the index test. In separation, converting a positive Rabin input to a parity candidate costs only one exponential, already allowed for the complement of a parity negative input.

Thus for parity input we may take $a=2,1$ for the index and separation tests, respectively, and for Rabin input $a=3,2$. The guidability promise says that every target whose language is contained in the input language admits a guide with the local replay property of Section~\ref{sec:guided}. We use the given presentation as $A$ and skip both complementations. No guide is supplied and the bound excludes checking the promise. Then $a=1$ suffices since $h$ is polynomial after compression, and $a=0$ suffices for constantly many source priorities. Completion adds at most one new priority and preserves the guide on accepting runs.

\subsection{The monitor and the public arena}

The endpoints may be very large. We normalize them in binary to $b=1$ or $2$ and truncate $d$ to $h+2$ \emph{before} expanding the monitor. If $d>h+2$, the map $p\mapsto p+2$ already fits $A$ into the shorter interval. For separation $A$ recognizes the entire allowed language $U$, so either interval gives the criterion $P\subseteq U$. Restoring the original translation takes only binary arithmetic on labels.

We can omit the $C$ immediately inside an odd restart, or inside an even restart with $h>0$, in $M(h,d)$. In the even case the recursive body already starts with $C$ because $h-1$ is odd and $d$ even. The term still meets the hypotheses of Theorem~\ref{thm:width}. Every computation lifts to the original term by leaving the omitted counters untouched, and the guided policy of Lemma~\ref{lem:monitor} never ticks at those wrappers. Soundness and one-sided coverage therefore persist.

For example, the resulting B\"uchi monitor ($b=1,d=2$) needs only $\lceil h/2\rceil$ counters that can tick, one at each odd source ceiling. The base terms $R_1(\varnothing)$ and $R_2(C(\varnothing))$ have only restart and terminal moves, so one copy and unchanged cap suffice by positional determinacy. At each odd ceiling the sum and count multiply the copy bound by at most two, and each positive even ceiling contributes a factor $2W$. For $h=2r$ and $h=2r+1$ the respective bounds are $(4W)^r$ and $2(4W)^r$. Both cap maps iterate $u\mapsto 2W(u+1)$ just $r$ times starting at $n$.

The syntax depth, counting all constructors, has a bound $\lambda=O(h+d+2)$. With $2^{O(\lambda)}$ possible addresses, the estimates in Section~\ref{sec:bounds} give
\[
 K\le(2W)^\lambda,\qquad F_M(W,n)+1\le(2W+1)^\lambda(n+1).
\]
The copy bound and the coefficient of $n+1$ are at level $a$, since $\lambda$ is constant for $a=0$ and bounded at level $a-1$ otherwise.

Only a single chain of subterms is active on a path. The deepest current address determines the summands selected at its ancestors. With a constant number of local statuses per level, including fresh or spent status, the number of controls and flag patterns is $2^{O(\lambda)}$.

One counter per depth suffices. A tick or restart that discards descendants clears every deeper register. Entering a different occurrence at the same depth requires such a discard at a common ancestor, so a newly used register is zero. Induction on steps now preserves every live value and the cost. Two successive substeps with idle padding handle a reset followed by an increment.

For $u'$ syntactic moves per state there are at most $(|\Delta|K)^{WKu'}$ response tables. The number $u'$ of choices of a row, an address and flags is at level $a$. The public arena stores an announcement until the direction is chosen and then supplies the full round as a letter, using an idle move on the announcement. Its size is at level $a+1$.

The private word test reads just one table entry per round. It retains the successor states, control, copy and any remaining operation plan, the latter using $O(\lambda)$ bits. We charge the scan of an explicit letter when enumerating transitions. Thus the state count $s$ and number $p$ of priorities are at level $a$, and the $\ell=O(\lambda)$ counters give $3^\ell$ at level $a$.

\subsection{Solving the word game and writing the witness}

The matrix monoid has size $z\le 2^{s^2(p+1)3^\ell}$, at level $a+1$. Products, ideal classes, stabilizations and the allowed emissions in~\eqref{eq:drop} can be tabulated in time polynomial in the explicit monoid size and entry lengths. Between rounds the register at stage $j$ of Section~\ref{sec:stages} is empty or contains a member of $H_j$. Thus all registers together have at most
\[
                     \prod_{j=1}^m(1+|H_j|)\le 2^z
\]
joint states, since a register stores one product, regardless of the length of the list giving rise to it.

A round consists of the public move and at most $z$ stage updates. The return test of Section~\ref{sec:condition} uses the old register at the deepest stage, its arrival and the product of the later registers. The stage data and choices take polynomially many bits in $z+s$. The public move and letter have explicit lengths at level $a+1$.

There are at most $2m\le2z$ round priorities, with priority zero on intermediate vertices when subdividing a round. The game graph has size $v$ at level $a+2$ and number of priorities $l'$ at level $a+1$, and can be enumerated at level $a+2$. For $V$ public round-boundary vertices, only the public vertex and registers persist, so a positional strategy needs at most $V2^z$ round configurations.

A parity-to-safety reduction suffices to solve the game (compare~\cite[Lemmas~4.2 and~4.3]{BJW}). For priorities on vertices, let $v_e$ count the vertices of odd priority $e$. The safety condition allows at most $v_e$ visits to $e$ since the last larger priority or the start of play. A positional strategy winning for maximum-even parity respects these limits, since a repeated vertex of priority $e$ with no larger priority in between would give a repeatable losing cycle. Conversely an infinite play respecting the limits cannot have an odd recurrent maximum.

The safety game has at most $v\prod_{e\ \mathrm{odd}}(v_e+1)\le v(v+1)^{l'}$ positions up to a sink. Iteratively deleting forced losses and retaining a safe successor at each surviving vertex of $P$ takes polynomial time in this size and yields a finite-memory strategy at level $a+2$.

For a positive decision we can use the a priori bound $q_{\mathrm{str}}\le V2^z$ by positional determinacy, even if the safety solver returns a strategy with additional memory. To bound $c_m$ in~\eqref{eq:cost}, observe that $\gamma(r-1)\ge r$ for $r\ge1$, so $\gamma(r)\le 2^r$ by induction. Each class thus contributes a factor at most $1+C_H\le3^{|H|}$, and multiplying over the partition of the monoid gives $c_m\le3^z$.

Consequently the following word cap and tree cap both stay at level $a+2$.
\[
                n_*=2(V6^z-1),\qquad N'=F_M(W,n_*).
\]
The states of $A_{N'}$ enumerate source states, controls, delayed output priorities and vectors in $\{0,\dots,N'\}^{O(\lambda)}$. Enumerating child tuples and checking each row stays at the same level, since the directions are explicitly listed. This proves the upper bounds.

\begin{prop}[Lower bound]
On full binary trees the index problem is EXPTIME-hard for every fixed interval $J$ containing an even priority. Here binary means two directions. The nonempty alphabet is listed explicitly as part of the input.
\end{prop}
\begin{proof}
Walukiewicz's reduction~\cite[Theorem~4.1]{Wal} needs a fixed regular language $H$ that is not $J$-feasible. We give a direct choice for our conventions (see also~\cite[\S5.1]{Loding}). For an even singleton let $H$ consist of the trees over $\{0,1\}$ with a node labelled $1$. An odd search state guesses a path to such a node, sending the unused children along the path and both children at its end to an accepting sink. Trees with a single $1$ at increasing depths converge to the all-zero tree, so $H$ is not closed.

Otherwise $J$ contains both parities. A tree over $\{\mathrm{Even},\mathrm{Odd}\}\times J$ describes a game in which the named player chooses a child. Even wins if the largest recurrent priority is even. Let $H$ consist of the trees on which Odd wins. A parity automaton guesses Odd's choices, sending the unchosen child to an accepting sink. It follows both children at Even's nodes and emits $p+1$ at each visited node of priority $p$. The run accepts precisely when the guessed strategy wins against every sequence of Even's choices.

Suppose a $J$-automaton $C$ recognizes $H$. We complete it with an odd sink in $J$. Given a tree $t$, unfold the acceptance game of $C$ on $t$ as a binary game tree. Even chooses a row through a finite binary tree of choices, duplicating options as needed, and Odd chooses a direction. Every node of this round carries the priority of the source state. Repeating that priority a positive finite number of times preserves the winning condition.

To obtain $F(t)$ we add a fixed root of any priority in $J$ with two identical copies of the unfolding below it. This leaves the winner unchanged. Now the labels of $F(t)$ at depth $k$ depend only on labels of $t$ at depths strictly less than $k$, since each simulated round takes at least one level. We can therefore define a fixed point $t=F(t)$ one level at a time. On this tree $C$ accepts exactly when Even wins, whereas membership in $H$ says that Odd wins the same game. Determinacy gives a contradiction.

We now reduce the EXPTIME-hard universality problem for nondeterministic parity automata on binary trees~\cite[proof of Theorem~5.2]{Loding}. Given such an automaton $B$, we accept if the left subtree belongs to $L(B)$ or the right subtree belongs to $H$. Over the union of the two nonempty alphabets we apply a letterwise retraction onto each, fixing its own letters. A root choice between the two tests, with an accepting sink on the unused side, gives a polynomial construction since $H$ is fixed.

If $B$ is universal, one even priority suffices. Otherwise fix a left subtree rejected by $B$ and a root letter. In a putative $J$-automaton consider the root rows on this letter whose left state accepts the fixed subtree. The union of the languages of their right states, restricted to the alphabet of $H$, must equal $H$. A fresh initial state of any priority in $J$ can copy all their outgoing rows, since only the first priority changes. This works even for an empty union and contradicts the choice of $H$.
\end{proof}

An odd singleton admits only the empty language, while the even singleton case is EXPTIME-complete for parity input~\cite[Theorems~5.1 and~5.2]{Loding}. The general upper and lower bounds remain apart.

\subsection{Weak definability on binary trees}\label{sec:weak}

On full infinite binary trees, Rabin's characterization~\cite{RabinWeak,CKLV} reduces weak monadic second-order definability, where quantified sets are finite, to B\"uchi feasibility of $L$ and its complement. Given a B\"uchi presentation, Colcombet et al.~\cite[Theorem~10]{CKLV} decide weak definability and Skrzypczak and Walukiewicz~\cite[Theorem~1]{SW} also decide Borelness. The test here starts from arbitrary parity or Rabin input and concerns weak definability only.

The first complementation in Section~\ref{sec:guided} already produces a guidable presentation $D$ of the complement, ready for the second test. Its table and highest priority are at levels $1,0$ for parity input and $2,1$ for Rabin input, so reusing it costs no extra exponential. Deciding weak definability and constructing an equivalent weak alternating automaton take at most fourfold exponential time for parity tables and fivefold for Rabin tables. Kupferman and Vardi~\cite[Theorem~2]{KV} give a polynomial conversion from complementary B\"uchi automata.

The test is EXPTIME-hard by the preceding universality reduction with $H$ outside the nondeterministic B\"uchi class. The full language is weakly definable, whereas in the negative case even a B\"uchi presentation would give one for $H$.

For separation, suppose $P$ is given by a nondeterministic B\"uchi automaton. A weakly definable separator of $P$ from $N$ exists exactly when a nondeterministic B\"uchi separator of $N$ from $P$ exists. Necessity follows by complementing the weak separator. Conversely the reverse separator and $P$ are disjoint B\"uchi languages, so Rabin's separation property applies~\cite[Theorem~2.4]{HMN}. With $P$ on the negative side in Section~\ref{sec:separation}, decision and construction take at most threefold exponential time even for Rabin input on the other side. Complementation exchanges the two sides of weak separation.

\begin{prop}[Weak separation of disjoint B\"uchi languages]
Two disjoint B\"uchi automata with $n_1,n_2$ states after completion admit a weak alternating separator with at most $n_1n_2$ states, constructible in polynomial time.
\end{prop}
\begin{proof}
In the joint-offer game of Section~\ref{sec:guided}, completed by rejecting sinks if necessary, let $F_i$ consist of state pairs accepting in coordinate $i$. We need a positional direction strategy preventing infinitely many visits to both $F_1$ and $F_2$ (see also~\cite[Algorithm~1]{MS}).

In the remaining subgame, the offer player's attractor to $F_i$ consists of positions from which that player can force a visit to $F_i$. It grows by adding own vertices with some successor inside and opposing vertices with all successors inside. If both attractors fill the subgame, the offer player can alternate visits forever, taking at least one step between visits.

Otherwise the complement of a deficient attractor is a region in which the direction player can stay forever within the subgame. Removing it together with its direction-player attractor records positional choices to reach that region and stay there. The remainder is closed under direction choices and lets the offer player stay inside. Each repetition removes at least one vertex, and the recorded choices allow departure from a removed layer only to an earlier layer. Disjointness therefore forces removal of the initial pair, and the recorded choices suffice.

In the graph of pairs reachable under these replies to arbitrary joint offers, no cyclic strongly connected component meets both $F_1$ and $F_2$, since a closed walk visiting both could be repeated. We assign priority zero to each component meeting $F_1$ and one to the others. At each pair and letter the transition is a disjunction over first-automaton rows of conjunctions over second-automaton rows. Each pair of rows contributes one formula atom sending its successor pair in the direction selected by the strategy.

An accepting first run supplies the disjuncts, forcing infinitely many visits to $F_1$. An accepting second run supplies opposing choices forcing infinitely many visits to $F_2$. Every infinite path eventually stays in a cyclic component, so the two cases respectively accept and reject. Acceptance is constant on each component, as required for weakness~\cite{MSS}. For complementary inputs the separator necessarily recognizes the first language.
\end{proof}

\section{Separation with a fixed negative language}\label{sec:fixed}

The two inputs to separation enter the branch game in different ways. The negative input determines the numerical test on paths through the tables. The positive input contributes only a candidate run, which both players can see. We can exploit this distinction by keeping the candidate out of the matrix monoid.

\begin{prop}[Fixed negative language]
For a fixed regular negative language $N$, including its presentation, alphabet and directions, separation for a positive parity table and a variable interval $J$ reduces in polynomial time to a finite parity game. Given a positive decision, a polynomial-size separator can be written in polynomial time. With a fixed bound on the number of positive priorities, decision also takes polynomial time and a cap linear in the positive state count suffices.

Conversely, for each fixed interval containing an even priority there is a fixed negative language on binary trees for which parity games reduce to separation even on disjoint inputs.
\end{prop}

\subsection{A public test for rejection of the candidate}

The allowed language $U=\neg N$ has a fixed guidable presentation. Translation and truncation as in Section~\ref{sec:time} leave finitely many monitors. If the stages of Section~\ref{sec:word} operate only on the path test~\ref{item:path}, ignoring the candidate field of the letter, their number $m$, registers and move sets are bounded independently of the positive language $P$.

The round boundaries matter for the state count. Builder announces a row and table and Inspector chooses a direction \emph{before} their joint letter is read. The vertex holding the announced row is internal to that move. During any forced substeps the public control stores only the next candidate state and a fixed phase, while the remaining operation plan is private. We use the complementary candidate priority on the first substep, with zero on padding. Inspector's objective is
\[
 \text{\ref{item:fair}}\quad\land\quad
 \bigl(\text{candidate rejects}\quad\lor\quad\text{\ref{item:cut}}\bigr).
\]

Why must~\ref{item:fair} hold even on a rejecting candidate branch? The cycle argument of Section~\ref{sec:recurrence} needs to bound the cost of \emph{every} prefix, before it is known whether the candidate will accept. Unconditional fairness supplies precisely this bound. Only on accepting candidate branches do we have to concatenate private paths. Conversely the public coverage strategy enforces~\ref{item:fair} on every outcome and proves~\ref{item:cut} whenever the candidate accepts. Thus the guarded test, also used in the companion source~\cite{PW}, preserves the equivalence with a uniform bound.

To express the guard by parity we compress the completed positive table's priorities and add one to each, so that an even recurrent maximum means rejection. Let $p$ bound the resulting codes and $t$ be the least even integer above $p$. Each stage records the maximum code since its previous arrival, including the present round, and clears this accumulator after an arrival.

Successive stages receive disjoint increasing bands of priorities of width $t+2$ with even starting points. The offset in the band of the deepest arrival is
\[
\begin{cases}
 1 &\text{at an unstable stage},\\
 t &\text{at a stable stage on a hit},\\
 \text{the accumulated maximum} &\text{at a stable stage otherwise}.
\end{cases}
\]
At the last stage receiving infinitely many arrivals, stability is equivalent to~\ref{item:fair}. Infinitely many hits there give~\ref{item:cut}. Otherwise, at a stable stage the successive maxima cover consecutive nonempty blocks of a tail, leaving exactly the test for candidate rejection.

With $q$ completed positive states the game has $O(q(p+1)^m)$ round configurations and $O(m(p+1))$ priorities. Enumerating intermediate choices from explicit rows and fixed tables gives a polynomial-size graph. By positionality and~\eqref{eq:cost} the full configuration count yields a word cap of order $O(q(p+1)^m)$ without recovering a strategy. The fixed affine cap map of Section~\ref{sec:bounds} preserves this order.

The separator has a fixed number of counters and directions, so writing its capped table and restoring the original priority labels take polynomial time. The constants and degree may depend on the fixed presentation. When $p$ is bounded the cap is linear in $q$ and the safety reduction of Section~\ref{sec:time} is polynomial as well.

\subsection{A converse in the worst case}

For the fixed interval $J$ let $H$ be a fixed regular binary-tree language outside its class. We take $N$ to require the right subtree to lie outside $H$. The variable positive language $P$ requires a left subtree accepted by a parity table $B$ and a right subtree in $H$. The inputs are disjoint. If $B$ is empty the empty language separates. Otherwise fixing an accepted left subtree and a root letter gives a $J$-presentation of $H$ from any separator, by the root-row argument of Section~\ref{sec:time}.

To relate this emptiness test to a finite total parity game, binary choice trees of least priority first reduce all menus to size at most two. At a vertex of the even player a row chooses one successor and sends it to both children. At a vertex of the odd player the two children receive the two successors, duplicating a singleton. The automaton ignores letters. Unfolding a winning strategy gives an accepting run, and fixing a child on duplicated moves recovers a winning strategy from such a run. Exchanging players and adding one to priorities interchanges the answers if necessary. The final example in Section~\ref{sec:relative} shows that $H$ can even be recognized deterministically.

\section{Separation inside a deterministic language}\label{sec:relative}

Suppose a total deterministic parity automaton $D$ specifies the allowed language $U$, and a nondeterministic parity automaton $B$ specifies the positive language. Neither table is fixed. Determinism makes it possible to see the obstructions to separation directly on a product graph. A parity game for pruning followed by polynomial graph searches suffices for every interval. We first examine the B\"uchi case, where a single branching row explains the obstruction.

\subsection{Two directions of one row}\label{sec:split}

Pruning deletes from $B$ every state of empty language and every row using such a state. A finite parity game, with row choice followed by direction choice, determines the surviving states. If the initial state disappears the empty language suffices. Otherwise let $G$ be the reachable graph of state pairs $x$ of $B$ and $D$. Throughout this section
\[
       p(x)\ \text{is the positive priority of }B,\qquad
       u(x)\ \text{is the priority of }D\text{ for the allowed language}.
\]

A product row pairs a surviving row with the unique deterministic row on the same letter. Its edges retain both row and direction. Any finite path extends to a tree accepted by $B$ by grafting accepting runs at the sides and frontier. An infinite path extends in the same way if its $p$-sequence accepts. We call these fillings \emph{productive grafts}.

The split loops of Niwi\'nski and Walukiewicz~\cite[\S3.2]{NW} compare two loops of one deterministic automaton. Here one loop must permit indefinite waiting in an accepting run of $B$. The other must defeat $D$ if repeated. Writing $u$ also for the priority map on $Q_D$, let
\[
                 O_D=\{u(q):q\in Q_D,\ u(q)\text{ odd}\}.
\]
For each $h\in O_D$ let $G_h$ be the subgraph of $G$ induced by $u\le h$.

\begin{prop}[B\"uchi separation]
A nondeterministic B\"uchi language between $L(B)$ and $U$ exists exactly when $G$ has neither of the following obstructions.
\begin{enumerate}
\item A nonempty closed walk with even $p$-maximum and odd $u$-maximum.
\item For some $h\in O_D$ a strongly connected component $C$ of $G_h$ contains a vertex with $u=h$. At some $x\in C$ a single product row has two distinct directions leading into $C$. The edge in one of these directions lies on a nonempty closed walk in $C$ with even $p$-maximum.
\end{enumerate}
\end{prop}

The two directions in the second obstruction belong to the \emph{same row}. They may even have the same destination. Within $C$ the two continuations look as follows.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,82)
  \put(180,73){\makebox(0,0){one product row at $x$}}
  \put(157,63){\vector(-3,-1){63}}
  \put(203,63){\vector(3,-1){63}}
  \put(121,63){\makebox(0,0){$\delta$}}
  \put(239,63){\makebox(0,0){$\delta'$}}
  \put(180,47){\makebox(0,0){$\delta\ne\delta'$}}
  \put(88,32){\makebox(0,0){$y\ \rightsquigarrow\ (p=e)\ \rightsquigarrow\ x$}}
  \put(272,32){\makebox(0,0){$z\ \rightsquigarrow\ (u=h)\ \rightsquigarrow\ x$}}
  \put(88,11){\makebox(0,0){wait with even $\max p=e$}}
  \put(272,11){\makebox(0,0){detour with odd $\max u=h$}}
\end{picture}
\end{center}
Here $\rightsquigarrow$ may have length zero. What matters is the choice of two directions, which is impossible on unary trees.

The first obstruction is exactly failure of containment. On a violating branch the recurrent edges form a strongly connected graph after transient edges disappear, so a closed walk can visit both maxima. Conversely a path to the walk followed by infinite repetition extends to a positive tree outside $U$.

Both tests take polynomial graph searches after pruning. For the first we restrict both priorities by candidate maxima and look for a cyclic component attaining both. For the second, inside $C$ we restrict $p$ by a candidate even maximum and test whether a cyclic component attaining it contains the specified edge. The other child need only belong to $C$.

\begin{proof}[Why a split prevents separation]
Suppose a separator has $s$ states. At the end of a path to the split, the waiting walk beginning with $\delta$ is repeated forever. At each designated return the child in direction $\delta'$ begins the detour through $u=h$ back to $x$. From its endpoint the same construction continues with one fewer detour available. When none remain the other child receives a productive graft, as does every unused child. Starting with $s$ detours available gives one tree in $L(B)$, since each branch either enters a graft or eventually follows the waiting walk forever.

In an accepting separator run we can wait until an accepting state has occurred, then take the detour at the next designated split. After $s$ such choices, two of the initial split and the $s$ detour endpoints have the same separator state. The intervening half-open context contains an accepting visit and a visit to $u=h$, with no larger $u$. Repeating the context gives an accepted tree outside $U$. Indeed the cuts have the same product vertex, so determinism forces $D$ to replay the same rejecting path.
\end{proof}

\subsection{A threshold for the converse}\label{sec:threshold}

Suppose both obstructions are absent. To count a visit to an even $u$ towards B\"uchi acceptance, we must rule out certain later visits to higher odd priorities. For each $h\in O_D$ above $u$, the promise is to avoid $h$ as long as the path stays in the current component of $G_h$. One threshold will record all these promises.

Let $k=|O_D|$. The thresholds are the elements of $O_D\cup\{\infty\}$. For an edge $e:x\to y$ define
\[
 b(e)=\min\{h\in O_D:x\text{ and }y\text{ lie in the same strongly connected component of }G_h\},
\]
with $\min\varnothing=\infty$. Membership in the same component persists as $h$ increases through $O_D$.

The separator guesses product rows and carries a threshold $r>u(x)$ at $x$, initially $\infty$. Across $e:x\to y$ the child threshold $r'$ must satisfy
\[
                         u(y)<r'\le\max\{r,b(e)\}.
\]
A state is accepting when $u(x)$ is even and $r$ is the least threshold strictly above $u(x)$. There are at most $(k+1)|Q_B||Q_D|$ states. Enumerating the simultaneous guesses for all children can cost a factor $(k+1)^{|\Delta|}$ per parent state and product row.

\begin{example}[A gap between odd priorities]
On the binary tree over one letter let $B$ have one accepting state with both children returning to it. Let $D$ use priority $1$ at the root and $5$ at its children, sending all grandchildren to $x$. The remaining rows are $x\mapsto(x,y)$ and $y\mapsto(x,x)$, with $u(x)=0$ and $u(y)=2$. Both automata accept. Here $O_D=\{1,5\}$ and $b(x\to y)=5$. We may use $\infty$ at the first two levels, $1$ at $x$ and $5$ at $y$.

Minimizing over all odd integers would give $3$ on $x\to y$. An accepting visit to $x$ would then require $r=1$ and a child threshold $2<r'\le3$ at $y$. No such threshold is available, so the branch always going left would have no accepting visits.
\end{example}

\begin{proof}[Correctness of the threshold construction]
For soundness, a branch with odd recurrent $u$-maximum $h$ would eventually stay in a single component of $G_h$. Every edge of this tail has $b(e)\le h$. An accepting visit there forces $r\le h$, and the inequality propagates forever, precluding any later visit to $u=h$.

For completeness, pair an accepting $B$-run with the deterministic run. A priority $h\in O_D$ is a \emph{threat} at a node if a path in this run from the node to a descendant of priority $u=h$ stays in one component of $G_h$. The path may have length zero. At every node we choose the least threshold strictly above $u(x)$ and all threats, raising the root threshold to $\infty$.

To check the edge inequality, suppose $h_0=\max\{r,b(e)\}$ is finite. Then $h_0\in O_D$ and the endpoints lie in one component of $G_{h_0}$. Equality $u(y)=h_0$ would already be a threat at the parent, and any threat at the child of height $h\ge h_0$ would extend to the parent. The child's chosen threshold is consequently at most $h_0$.

On any branch the recurrent $u$-maximum $d$ is even by containment. For each $h\in O_D$ above $d$ the branch eventually stays in a component $C$ of $G_h$. If $C$ contains $u=h$, only finitely many rows along this tail can have a second child in $C$. Otherwise a row with the same continuing direction would recur infinitely often. A segment between late returns could capture the even recurrent $p$-maximum with no larger $p$, giving the forbidden split.

After the last such split, a path staying in $C$ must follow the branch, which eventually avoids $h$. If $C$ lacks $h$, there was no threat there to begin with. Thus all threats above $d$ eventually disappear, and every sufficiently late visit to $u=d$ is accepting. The assignment was made on the whole tree, so it works simultaneously on every branch.
\end{proof}

\begin{remark}[Many directions]
One extra bit per state avoids the exponential choice of child thresholds. A node receives an upper bound $R\in O_D\cup\{\infty\}$ with $R>u(x)$, initially $\infty$. It may wait with $r=R$ or, when $u(x)$ is even, mark the node and set $r$ to the least threshold above $u(x)$. Each child receives $R'=\max\{r,b(e)\}$ and a bit saying whether the parent marked. The row is unavailable if any child fails $R'>u(y)$. The bit, initially zero, gives the B\"uchi condition. Thus $2(k+1)|Q_B||Q_D|$ states suffice with at most two choices per state and underlying product row.

Indeed, the chosen $r$'s form a legal threshold run with every mark an accepting visit. At the root we may restore $\infty$ and disregard its mark, since raising the root threshold only relaxes the child bounds. Conversely, marking precisely the accepting visits of a given threshold run recovers its values at marks and uses at least those values while waiting. Induction keeps each old child value within the transmitted bound. Delaying marks by one edge preserves infinitely many visits on each branch.
\end{remark}

\begin{example}[The binary trees of the introduction]
Let $U$ require finitely many $b$'s on each branch and $P_k$ at most $k$ on each branch. A fixed deterministic co-B\"uchi automaton recognizes $U$, and a partial all-accepting table with $k+1$ states recognizes $P_k$ by counting down. Any B\"uchi separator needs at least $k+1$ \emph{accepting} states.

Indeed, let $t_0$ be the all-$a$ tree. In $t_{j+1}$ each node of an infinite left spine labelled $a$ has a right child labelled $b$ whose two subtrees are copies of $t_j$. In an accepting run on $t_k$ we can select an accepting visit on each successive spine, descending through its right child to the next smaller tree each time, until we reach an accepting visit in $t_0$. Equal states at any two of the $k+1$ chosen visits would permit pumping a context with a $b$ and an accepting state, contradicting containment in $U$. Hence the linear order for fixed $D$ is necessary.
\end{example}

On binary trees this B\"uchi test also decides weak separation in the present setting. The complement of $U$ has a nondeterministic B\"uchi automaton guessing a branch and its largest recurrent odd priority, as in Section~\ref{sec:time}. Section~\ref{sec:weak} then converts the two disjoint B\"uchi presentations into a weak separator.

\subsection{Co-B\"uchi separation}\label{sec:co}

The co-B\"uchi obstruction needs no split, as in the single-automaton pattern of~\cite[\S3.1]{NW}. For each even $e$ of $B$ we consider the strongly connected components of the subgraph $p\le e$ containing a vertex of priority $p=e$. A separator exists exactly when none of these components contains a nonempty closed walk of odd $u$-maximum. This too is a polynomial graph test after pruning.

\begin{proof}
If such a walk exists, a branch can repeat it in successively longer blocks, visiting $p=e$ and returning within the component between blocks. The branch accepts for $B$ and extends to an accepted tree. In a co-B\"uchi separator run it eventually sees only accepting states. Within a sufficiently long later block two starts of the walk then have the same separator state. Pumping between them preserves acceptance and forces rejection by $D$.

Conversely, the selected components are nested or disjoint since the subgraphs increase with $e$. The separator guesses product rows, emitting priority zero on edges internal to a maximal selected component and one on every other edge. Storing the edge priority in the child state gives at most $2|Q_B||Q_D|$ states.

Every accepting $B$-branch eventually stays in a selected component, by its largest recurrent $p$. Conversely a branch with only finitely many priority-one edges eventually remains in a single maximal selected component. An odd recurrent $u$-maximum there would give a forbidden closed walk.
\end{proof}

\subsection{From two priorities to an arbitrary interval}\label{sec:patterns}

The two tests of Sections~\ref{sec:split}--\ref{sec:co} suggest how to extend the pattern method of Niwi\'nski and Walukiewicz~\cite[\S\S3--4]{NW}. For $[0,1]$ it suffices to find a deterministic bad walk inside a region where $B$ can accept by returning to an even maximum. For $[1,2]$ the bad walk must be accessible by a detour from the very row that permits indefinite accepting waits. What changes for $[0,2]$?

A separator could now use priority zero throughout the wait. To force a visit to priority two we need a co-B\"uchi obstruction \emph{inside} the waiting region. This accounts for the drop by two in the recursion below. The positive ceiling $e$ on $p$ controls infinite waiting, while the deterministic ceiling $h$ on $u$ controls the detour.

We may assume containment, since its failure already precludes separation. Every path with even recurrent $p$-maximum then has even recurrent $u$-maximum, also from an arbitrary reachable vertex, by productive grafting. All subgraphs below are induced, with edges still distinguished by row and direction. A strongly connected component is \emph{cyclic} if it contains a nonempty closed walk. For a subgraph $S$ we use two families.
\begin{itemize}
\item $\mathcal P(S)$ consists of cyclic components of $S\cap\{p\le e\}$ meeting $p=e$, for all even $e$.
\item $\mathcal U(S)$ consists of cyclic components of $S\cap G_h$ meeting $u=h$, for all $h\in O_D$.
\end{itemize}
For $A\in\mathcal P(C)$, we say that $A$ \emph{splits in $C$} if a row at a vertex of $A$ has one child in $A$ and a different direction leading into $C$. The two directions may lead to the same vertex.

For a fixed lower endpoint $i$ let $\mathsf{Bad}_t(S)$ record an obstruction for $[i,t]$. For the formal empty interval, denoted by $t=i-1$ even when $i=0$, the predicate holds on every nonempty domain. For $t\ge i$ the recursion is as follows.
\begin{enumerate}
\item If $t=i$ is even, $\mathsf{Bad}_t(S)$ holds exactly when $\mathcal U(S)$ is nonempty.
\item If $t$ is odd, $\mathsf{Bad}_t(S)$ holds exactly when $\mathsf{Bad}_{t-1}(A)$ holds for some $A\in\mathcal P(S)$.
\item If $t>i$ is even, $\mathsf{Bad}_t(S)$ holds exactly when some $C\in\mathcal U(S)$ contains an $A\in\mathcal P(C)$ that splits in $C$ and satisfies $\mathsf{Bad}_{t-2}(A)$.
\end{enumerate}
Thus for $[1,2]$ the lower test is automatic, while for $[0,2]$ it asks for a closed walk of odd $u$-maximum inside $A$.

\begin{prop}[Separation inside a deterministic language]
After pruning and the containment test, a separator with priorities in $[i,j]$ exists exactly when $\mathsf{Bad}_j(G)$ is false. The test takes polynomial time even when the endpoints are written in binary. A separator can be written in polynomial time for fixed interval length and in at most singly exponential time in general, including when the direction set varies.
\end{prop}

\subsection{Forcing a priority above the current ceiling}

Suppose a separator with $s$ states and priorities in $[i,j]$ exists. In an accepting run a nonempty half-open branch segment between equal separator states and equal product vertices cannot have even maximum separator priority and odd maximum $u$. Repeating the context with all its side trees would contradict containment in $U$.

Only the outermost test can have odd top. For true subproblems with even top we need a stronger induction assertion in which the order of choices matters. The positive tree and all its rows must be fixed before any separator run is seen. Only the choice of a path through that tree may depend on the run.

\begin{claim}[Forcing a path to a hole]
For each true even-top subproblem $\mathsf{Bad}_t(S)$ reached from $\mathsf{Bad}_j(G)$ there is, from some vertex in $S$, a possibly infinite tree of product rows with designated holes. Paths to holes stay in $S$, and each hole specifies the product vertex at which to continue. Every infinite branch avoiding holes accepts for $B$. In every completed positive run containing this tree, for every accepting separator run, some path to a hole sees a separator priority greater than $t$ \emph{before} the hole.
\end{claim}

\begin{proof}
All unused side branches receive productive grafts. The formal empty interval is queried only on a cyclic positive component. There a single internal edge to a hole suffices, since every priority is at least $i$. For an even singleton we use $s$ repetitions of a closed walk of odd $u$-maximum, leaving a hole at the end. In the absence of a higher priority the $s+1$ boundary states force the forbidden repetition.

For even $t>i$ let $C,A$ witness the obstruction with maxima $h,e$ and splitting row at $x$. In the waiting direction the path enters $A$, visits $p=e$ there and leads to a copy of the tree for $\mathsf{Bad}_{t-2}(A)$. From each of its holes a path in $A$ returns to $x$, where the construction repeats. In the other direction the detour visits $u=h$ and returns to $x$ within $C$.

We start with $s$ detours available. Each detour leads to a copy with one fewer available, and the last ends in a hole at $x$. This specifies all copies and all returns at once. An infinite branch avoiding holes either stays in a graft or an inner tree, or eventually completes infinitely many waits, visiting $p=e$ infinitely often under that ceiling. In every case it accepts for $B$.

Now consider an accepting separator run on a completion. At a split with a detour still available, finitely many waits suffice to return to the split having seen a priority at least $t$ before the return. Indeed, in each wait the induction assertion selects a path through the inner copy seeing at least $t-1$. These choices use the restriction of the same completed run. If no finite sequence sufficed, continuing in this way forever would give an infinite branch with odd recurrent maximum $t-1$.

After such a sequence we take a detour and repeat until the final hole. If there was no priority above $t$ before that hole, two of the $s+1$ split boundaries, initially and just after the successive detours, have the same separator state. Between them the maxima are $t$ and $h$, a forbidden repetition.
\end{proof}

For even $j$ a true $\mathsf{Bad}_j(G)$ is now impossible. Reachability lets us attach the asserted tree below the original root, and every hole can be filled by a productive graft. The separator must accept the resulting positive tree but cannot use a priority above $j$.

For odd $j$ the obstruction gives an $A$ of positive maximum $e$ with $\mathsf{Bad}_{j-1}(A)$. At each hole of its tree a path returns through $p=e$ to the start of a fresh copy, using nonempty connecting walks when necessary. The resulting tree has no holes. Every branch traversing infinitely many copies accepts for $B$ by its visits to $e$, and branches eventually staying in one copy accept by construction.

In an accepting separator run the assertion lets us follow, in every copy, a path to a former hole carrying a priority at least $j$. The resulting infinite branch has odd recurrent maximum $j$, a contradiction.

\subsection{One computation for the whole positive tree}

For the converse we construct, whenever $\mathsf{Bad}_t(S)$ is false, a finite monitor on product rows within $S$. A child outside $S$ ends the local computation on that branch. We prove two assertions with different quantifiers.
\begin{enumerate}
\item For \emph{every} legal computation, acceptance on an infinite internal branch implies that its recurrent $u$-maximum is even.
\item On \emph{every} tree of rows whose infinite internal branches have even recurrent $p$-maximum, there is \emph{one} legal computation accepting all those branches.
\end{enumerate}
These assertions allow a monitor to start partway down a tree and to be discarded at an exit. At the root we guess productive $B$-rows and propagate $D$ deterministically. All monitors at a node read the same row.

For an even singleton the constant output $i$ suffices, since an internal branch with odd recurrent $u$-maximum would give a component in $\mathcal U(S)$.

For odd $t$ the monitor tries the members $A$ of $\mathcal P(S)$ cyclically in a fixed order. While the current vertex lies in the chosen $A$, its monitor at $t-1$ runs. At a vertex outside $A$ the trial fails, emitting $t$ and advancing to the next trial, which starts afresh at the next vertex. With no members the output is constantly $t$. Infinitely many failures reject, and otherwise the final trial ensures soundness.

Every positive infinite internal branch eventually stays in a member of $\mathcal P(S)$, by its recurrent $p$-maximum. A branch with infinitely many failures would eventually try that member and never leave it. Thus failures cease on every such branch. In the odd singleton case the family must be empty, so there is no positive infinite internal branch.

For even $t>i$ the threshold construction runs inside $S$, ignoring exits. Every recursive call uses the same thresholds $O_D\cup\{\infty\}$. For an internal edge we recompute $b(e)$ by minimizing over $h\in O_D$ with the component test in $S\cap G_h$, again taking $\infty$ for an empty minimum.

A mark, here taken without the one-edge delay, emits $t$. In parallel the monitor tries cyclically all $A\in\mathcal P(C)$ with $C\in\mathcal U(S)$ and $\mathsf{Bad}_{t-2}(A)$ false. A failed trial emits $t-1$, a continuing trial uses its monitor at $t-2$, and an empty family gives a constant $t-1$. A mark overrides the output without interrupting the trial.

For any legal computation infinitely many marks imply acceptance by $D$ by threshold soundness. With finitely many marks an accepting branch must settle in one successful trial, where the lower monitor ensures soundness.

For completeness, the threat assignment on the internal tree supplies the marks. On a positive branch the recurrent $u$-maximum $d$ is even by containment. If marks cease, infinitely many late visits to $u=d$ must have an outstanding threat at some fixed $h\in O_D$ above $d$, since there are only finitely many possible threats.

The branch eventually stays in one component $C$ at this ceiling. A path witnessing a late threat must diverge before reaching $h$, since the branch itself eventually avoids $h$. As such paths begin arbitrarily late, infinitely many rows on the tail have a second child in $C$. In particular $C\in\mathcal U(S)$.

At the even recurrent positive maximum the branch eventually stays in some $A\in\mathcal P(C)$. A late divergence then has its continuing child in $A$, so $A$ splits in $C$. Since $\mathsf{Bad}_t(S)$ is false, $\mathsf{Bad}_{t-2}(A)$ must be false as well. This is one of the trials, and hence failures eventually cease.

It remains to justify that the successful trials on different branches are compatible. The schedule of trial changes depends only on the product vertices, and the marks only on the threshold computation on the whole tree. For each trial at its starting node, the induction hypothesis supplies a single accepting local computation on the entire subtree up to its exits. These choices can be made for every trial, including those whose output a mark occasionally overrides. They agree on shared prefixes because each occurrence of a trial has just one computation. This proves the second assertion for both parities of $t$ and completes the construction.

\subsection{Decision, synthesis and the extra priority}

For the decision bound, every domain reached after the initial graph is a component cut out by one upper bound on each of $p,u$, allowing either bound to be absent. Tightening a bound inside a component gives components of the globally tightened graph, since a path leaving and returning would already have been inside the old component. For $n$ reachable product vertices there are thus at most $n(n+1)^2$ such domains.

Length counts the priorities in an interval. Under containment a length of $n+1$ already suffices. Grouping successive $p$-values of the same parity as in Section~\ref{sec:time} gives at most $n$ groups, with at most one unused priority at the bottom. Relabelling the product rows in this way recognizes the positive language. For shorter intervals only linearly many levels remain, and storing each subproblem's answer once yields polynomial time, including the same-row test.

For synthesis each level needs only the current domain, trial and threshold data. The two-choice implementation lets a mark be chosen at the parent, and the final emitted priority is stored in the children. A stack of depth at most the interval length has polynomially many values for fixed length and at most singly exponentially many in general. For each product row at most two choices at each level determine all child updates together. Hence the same bounds apply to writing the explicit separator after pruning, even when the number of directions varies.

\begin{example}[When $n$ priorities do not suffice]
After an even translation let the lower endpoint be $b=0$ or $1$ and the upper endpoint $d$. Let $H$ require an even recurrent maximum on every path of a binary tree with letters $0,\ldots,d+1-2b$. A deterministic automaton sends the current letter to both children as their new state and priority, starting at zero. With this automaton on both sides the reachable product is diagonal and complete, with both directions to each destination.

For $b\le t\le d$ the initial segment up to $m=t+1-2b$ satisfies $\mathsf{Bad}_t$. The even singleton uses the loop at one and the odd singleton the loop at zero. For odd $t$ above the bottom the positive ceiling $e=m$ is even. For an even step above the bottom the ceilings are $h=m$ and $e=m-1$, and the row at zero sending both children to zero supplies the split. The required lower tests persist on the larger segments since the same ceilings cut out the same components. Induction therefore gives the obstruction at $d$.

Thus $H$ lies outside the target class. For $b=1$ there are $n=d$ product vertices and the interval of length $n$ fails.
\end{example}

For each fixed interval containing an even priority we can also use this $H$ in the converse reduction of Section~\ref{sec:fixed}. Requiring $H$ on the right subtree is deterministic, so the parity-game lower bound on disjoint inputs holds even for a fixed deterministic upper language.

\section*{Verification and scope}

The \href{https://github.com/zxcipo753/uniform-decidability-nondeterministic-rabin-mostowski-parity-index/blob/main/formalization/verification.json}{statement map} pairs the main theorem and the five numbered results with their declarations in the \href{https://doi.org/10.5281/zenodo.25755157}{Lean 4 archive}. The kernel checks apply to those proofs. Several arguments here give the same conclusions by different constructions.

In the Lean theorem \texttt{finite\_input} a finite row table specifies a positive number of directions and either parity or a family of Rabin pairs. For ordered natural endpoints $i\le j$, both the Boolean decision and success of the constructor are equivalent to feasibility. Every returned automaton uses only priorities in the interval and recognizes the input language. The formal constructor searches encodings of finite tables whose type enforces the upper endpoint, checking the lower bound and both language inclusions. Its output specification agrees with the inclusion search in Section~\ref{sec:algorithm} and the direct construction in Section~\ref{sec:word}.

Lemma~\ref{lem:pump} assumes a guided pair of runs. The construction of the guidable presentation used in Corollary~\ref{cor:approx} is proved separately in Lean. The formal proof of Lemma~\ref{lem:monitor} uses the stated cap $3s+2$. The policy in Section~\ref{sec:monitor} gives $s-1$. For Theorem~\ref{thm:width} the archived proof uses a product bound on slots and three segments per width increment. Here two suffice because the smaller graph is shared and an old secondary body can continue into waiting.

For Lemma~\ref{lem:word} the archive allows a separate accepting run for each complete outcome under a common strategy and bound. It recognizes explicit factorizations before shortening and uses the same uniqueness of returns as Section~\ref{sec:condition}. Invalid candidate rows in the formal arena lead to an odd sink.

The formal proofs do not cover the more general deletion test~\eqref{eq:drop}, the quadratic estimate within a stable class or the bound linear in $q_{\mathrm{str}}$. The improved monitor and width estimates, separation, weak definability and the running-time analysis are also proved only in the paper. The time bounds concern the algorithms described here. We claim no running-time bound for the formal search.

The accompanying \href{https://github.com/zxcipo753/uniform-decidability-nondeterministic-rabin-mostowski-parity-index/blob/main/verify.py}{\texttt{verify.py}} checks small monitor graphs, paired cycles, adjacent indices and the failure of minimum-count projection. Assuming the local rank guarantees, it tests the transfers in the two- and three-segment constructions. The exhaustive two-state profile tests omit priorities, with separate tests on generated monoids carrying priorities. Other checks concern the guarded parity condition, threshold transmission and the graph criteria of Sections~\ref{sec:split} and~\ref{sec:patterns}. The interval checks compare the recursion with an enumeration of cyclic vertex sets. These finite tests neither implement the general decision procedure nor establish the unbounded inductions.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}